\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array,booktabs,longtable}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Power-free values of polynomials below the three-quarters barrier, at integers and at primes},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{citedtheorem}[theorem]{Cited Theorem}
\newtheorem*{hypothesisH}{Hypothesis~H}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\OAI}{\cite{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cstar}{c^{*}}

\begin{document}

\title[Power-free values below the three-quarters barrier]{Power-free values of polynomials below the three-quarters barrier, at integers and at primes}
\author{Tejasvi Singh Tomar}
\date{}

\begin{abstract}
Let $f\in\Z[x]$ be irreducible of degree $d$. Browning showed in 2011 that $f(n)$ is $k$-free for the expected proportion of integers $n$ when $k\ge(3d+1)/4$, and a recent unrefereed manuscript of OpenAI proves this for $k=d-2$ when $4\le d\le8$. Our main results are conditional on the correctness of that manuscript, and on nothing else. Assuming it, we show that its method gives the expected density for every $k\ge\lceil0.62\,d\rceil$ in every degree $d\ge8$, for every $k\ge\lfloor d/2\rfloor+3$ when $28\le d\le58$, and for $k\ge(4-2\sqrt3+o(1))\,d$ as $d\to\infty$; the choice of parameters is certified by exact computer calculations for $d\le400$ and by explicit bounds for larger $d$. On the way we prove that the results behind the manuscript's large-prime estimate hold for every exponent $k$, and that its bound at primes slightly smaller than $n$ holds for every irreducible quartic. We obtain the same densities for $k$-free values of $f(p)$ at primes $p$, together with the case $k=d-2$ for $4\le d\le8$ and simultaneous versions; for example, $p^4+2$ is squarefree for a positive proportion of primes.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Power-free values}
For an integer $k\ge2$, an integer $m$ is \emph{$k$-free} if $m\ne0$ and $\ell^k\nmid m$ for every prime $\ell$. For $f\in\Z[x]$ and an integer $q\ge1$ put
\begin{align*}
 \rho_f(q)&=\#\{a\bmod q:\ f(a)\equiv0\bmod q\},\\
 \rho_f^{*}(q)&=\#\{a\bmod q:\ \gcd(a,q)=1,\ f(a)\equiv0\bmod q\},
\end{align*}
and
\[
 c_{f,k}=\prod_{\ell}\Bigl(1-\frac{\rho_f(\ell^k)}{\ell^k}\Bigr),\qquad
 \cstar_{f,k}=\prod_{\ell}\Bigl(1-\frac{\rho^{*}_f(\ell^k)}{\varphi(\ell^k)}\Bigr),
\]
products over primes. For irreducible $f$ of degree $d$ one expects
\begin{equation}\label{eq:expect}
 S_{f,k}(X):=\#\{1\le n\le X:\ f(n)\text{ is $k$-free}\}=c_{f,k}X+o(X),
\end{equation}
and, at prime arguments,
\begin{equation}\label{eq:expect-primes}
 S^{*}_{f,k}(X):=\#\{p\le X\text{ prime}:\ f(p)\text{ is $k$-free}\}=\cstar_{f,k}\pi(X)+o(\pi(X)).
\end{equation}
The constant $c_{f,k}$ is positive exactly when $\rho_f(\ell^k)<\ell^k$ for every $\ell$, and $\cstar_{f,k}$ is positive exactly when $\rho^*_f(\ell^k)<\varphi(\ell^k)$ for every $\ell$.

For integer arguments, \eqref{eq:expect} is due to Ricci~\cite{Ricci} for $k\ge d$, to Erd\H{o}s~\cite{Erdos53} (infinitude) and Hooley~\cite{Hooley67} (asymptotic) for $k=d-1$, and to Nair~\cite{Nair76} for $k\ge(\sqrt2-\tfrac12)d$. Heath-Brown introduced the determinant method into the problem and obtained $k\ge(3d+2)/4$~\cite{HB06}; Browning improved this to $k\ge(3d+1)/4$~\cite{Browning11} (see also Xiao~\cite{Xiao17}). For binomials $x^d+c$, Heath-Brown~\cite{HB13} obtained $k\ge(5d+3)/9$, at integers and at primes. Erd\H{o}s singled out the squarefreeness of $n^4+2$ as an open question~\cite{Erdos53}. A recent unrefereed manuscript of OpenAI~\OAI{} proves \eqref{eq:expect} for $k=d-2$ and $4\le d\le8$, in particular for squarefree values of quartics, by a number-field form of the determinant method; with Browning's theorem this gives $k=d-2$ for all $d\ge4$~\cite[Cor.~1.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Granville~\cite{Granville98} showed that the $abc$ conjecture implies \eqref{eq:expect} for $k=2$ and all $d$.

For prime arguments, \eqref{eq:expect-primes} is classical for $k\ge d$ (Uchiyama~\cite{Uchiyama72}). For $k=d-1$ it was conjectured by Erd\H{o}s~\cite{Erdos53}, proved by Hooley for $d\ge51$~\cite{Hooley77} and by Nair for $d\ge7$~\cite{Nair76,Nair79}, by Helfgott for cubics~\cite{Helfgott14} and for quartics of sufficiently high entropy~\cite{Helfgott07}, by Browning for $d\ge5$~\cite{Browning11}, and in general by Reuss~\cite{Reuss15}, who also obtained a power-saving error term at integer arguments; see~\cite{Reuss15} for the history. Lapkova and Xiao~\cite{LX19} treat $k\ge(3d+1)/4$ for polynomials in several variables, including prime variables.

\subsection{Results}
The main results of this paper are conditional on Hypothesis~H, stated in Section~\ref{sec:oai}: that the unrefereed manuscript~\OAI{} is correct, results and proofs alike, under its own standing assumptions. Apart from Hypothesis~H, no assumption enters, and Corollary~\ref{cor:primes-all} and Theorem~\ref{thm:simultaneous} use it only in the cases indicated below. Our arguments need the results of~\OAI{} for every exponent $k$ and for primes $p$ with $p^k>X$, and, for quartics, for primes $X^{1-10^{-6}}<p\le X$ when $X<n\le2X$, whereas~\OAI{} states them for $k=d-2$ and $p>X$, and in the last range for $x^4+1$ only. We prove these extensions under Hypothesis~H (Theorems~\ref{thm:H2} and~\ref{thm:H3}, Appendix~\ref{app:H2}).

For $8\le d\le58$ let $k_0(d)$ be the least integer $k$ such that the finite parameter certificate of Section~\ref{sec:certificate}, computed with $K_0=3000$, $\tau=1/50000$, Rule~P and the rounding described there, succeeds for $(d,k')$ for every $k'$ with $k\le k'<\lceil(3d+1)/4\rceil$. Its values are listed in Table~\ref{tab:full} of Appendix~\ref{app:data}. For $28\le d\le58$, $k_0(d)=\lfloor d/2\rfloor+3$; for example, $k_0(8)=5$, $k_0(30)=18$ and $k_0(58)=32$, against Browning's exponents $7$, $23$ and $44$. The proofs use only the success of the certificate at $k=k_0(d)$; it fails at $k_0(d)-1$ for each $d$ with $8\le d\le58$ (Section~\ref{sec:remarks}). For $d\ge59$ put $k_1(d)=\lceil31d/50\rceil$, and $k_1(d)=k_0(d)$ for $8\le d\le58$; then $k_1(d)\le\lceil0.62\,d\rceil$ for every $d\ge8$.

\begin{theorem}[integer arguments]\label{thm:integers}
Assume Hypothesis~H. Let $f\in\Z[x]$ be irreducible over $\Q$ of degree $d\ge8$, and let $k\ge k_1(d)$; in particular, $k\ge\lceil0.62\,d\rceil$ suffices. Then $S_{f,k}(X)=c_{f,k}X+o(X)$.
\end{theorem}

For every $d\ge8$ we have $k_1(d)<\lceil(3d+1)/4\rceil$, and $k_1(8)=5<d-2$; so Theorem~\ref{thm:integers} and Theorem~\ref{thm:primes}(b) below are new for all $d\ge8$, except for binomials $x^d+c$ in most degrees (Section~\ref{sec:compare}). Over $8\le d\le58$ the ratio $k_0(d)/d$ lies between $0.54$ and $0.70$.

\begin{theorem}[prime arguments]\label{thm:primes}
Assume Hypothesis~H. Let $f\in\Z[x]$ be irreducible over $\Q$ of degree $d$. Then $S^*_{f,k}(X)=\cstar_{f,k}\pi(X)+o(\pi(X))$ in each of the following cases:
\begin{enumerate}[label=(\alph*)]
\item $4\le d\le8$ and $k\ge d-2$;
\item $d\ge8$ and $k\ge k_1(d)$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:primes-all}
Assume Hypothesis~H. For every irreducible $f\in\Z[x]$ of degree $d\ge2$ and every integer $k\ge\max(2,d-2)$, we have $S^*_{f,k}(X)=\cstar_{f,k}\pi(X)+o(\pi(X))$.
\end{corollary}

The cases $k\ge d$ of Corollary~\ref{cor:primes-all} are due to Uchiyama~\cite{Uchiyama72} and the case $k=d-1$ to Reuss~\cite{Reuss15}. For $d\ge9$ the exponent $k=d-2$ lies in the range $k\ge(3d+1)/4$ treated in~\cite{LX19}; we include a short proof based on Browning's large-range estimate (Section~\ref{sec:proofs}). The new cases are $k=d-2$ with $4\le d\le8$, except for binomials $x^d+c$ with $6\le d\le8$, which are covered by~\cite[Theorem~2]{HB13}, and for $f=x^4+1$, for which the case $k=2$ was derived from~\cite[Props.~1.4 and~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} in~\cite{Vengy26a}. For example, $p^4+2$ is squarefree for a proportion $\cstar\approx0.6473$ of primes, and $p^4+1$ for a proportion $\approx0.9799$ (Section~\ref{sec:numerics}).

\begin{corollary}\label{cor:all-degrees}
Assume Hypothesis~H. For every irreducible $f\in\Z[x]$ of degree $d\ge2$ and every integer $k\ge\max(2,\lceil0.62\,d\rceil)$, we have $S_{f,k}(X)=c_{f,k}X+o(X)$ and $S^*_{f,k}(X)=\cstar_{f,k}\pi(X)+o(\pi(X))$.
\end{corollary}

For $d\ge8$ this is Theorems~\ref{thm:integers} and~\ref{thm:primes}(b); for $d\le7$ it follows from the known cases $k\ge d-1$, from~\cite[Thm.~1.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} for $k=d-2$ at integer arguments, and from Corollary~\ref{cor:primes-all} at primes (Section~\ref{sec:proofs}). Thus, under Hypothesis~H, the exponent $\tfrac34$ of Browning's theorem is lowered to $0.62$ in every degree. In large degrees it can be lowered further.

\begin{theorem}[large degrees]\label{thm:large-degrees}
Assume Hypothesis~H. Let $f\in\Z[x]$ be irreducible over $\Q$ of degree $d$, and let $k$ be an integer. Then $S_{f,k}(X)=c_{f,k}X+o(X)$ and $S^*_{f,k}(X)=\cstar_{f,k}\pi(X)+o(\pi(X))$ in each of the following cases:
\begin{enumerate}[label=(\alph*)]
\item $k\ge\lceil\kappa_0d\rceil$ and $d\ge D(\kappa_0)$, for some pair
\[
 (\kappa_0,D(\kappa_0))\in\{(0.6,400),\ (0.58,700),\ (0.56,1900),\ (0.55,4800),\ (0.54,46000)\};
\]
\item $k\ge(4-2\sqrt3+\eps)d$ and $d\ge85/\eps^2$, for some $0<\eps\le1/5$.
\end{enumerate}
\end{theorem}

By~(b), the exponent tends to $4-2\sqrt3\approx0.536$ as $d\to\infty$: the asymptotics hold for $k\ge(4-2\sqrt3+\sqrt{85/d})\,d$ when $d\ge2125$. Part~(b) improves on~(a) only for $d>5.05\cdot10^6$; the constant $4-2\sqrt3$ is the limit of the explicit bounds of Section~\ref{sec:tail}, not necessarily of the method (Remark~\ref{rem:asym}).

\begin{theorem}[simultaneous values at primes]\label{thm:simultaneous}
Assume Hypothesis~H. Let $k\ge2$, and let $F_1,\dots,F_r\in\Z[x]\setminus\{0\}$ be separable over $\Q$, with every nonconstant irreducible factor of degree at most $k+2$. For a prime $\ell$ let $\Omega^*_\ell$ be the set of $a\in(\Z/\ell^k\Z)^\times$ with $\ell^k\mid F_i(a)$ for some $i$. Then
\[
 \#\{p\le X:\ F_i(p)\text{ is $k$-free for every }i\}=\cstar_F\,\pi(X)+o(\pi(X)),\qquad
 \cstar_F=\prod_\ell\Bigl(1-\frac{\#\Omega^*_\ell}{\varphi(\ell^k)}\Bigr).
\]
Hypothesis~H is used only if some factor has degree exactly $k+2\le8$.
\end{theorem}

Theorem~\ref{thm:simultaneous} is the prime-argument analogue of~\cite[Cor.~1.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which treats integer arguments, and its proof follows the proof of that corollary. At integer arguments, a lower density bound for $n^4+1$, $n^4+2$ and $n^4+3$ being simultaneously squarefree, conditional on~\OAI, is given in~\cite{Vengy26b}.

For example, $p^4+1$ and $p^4+2$ are simultaneously squarefree for a proportion $\approx0.6342$ of primes. The joint local condition can matter at prime arguments in a way that is invisible at integer arguments. For an odd prime $p$, $4$ divides $p^4+p+2$ if $p\equiv1\pmod4$ and $p^4+3p+6$ if $p\equiv3\pmod4$. So these two values are never simultaneously squarefree, although each is squarefree for a positive proportion of primes, and $n^4+n+2$ and $n^4+3n+6$ are simultaneously squarefree for a positive proportion of integers $n$, by~\cite[Cor.~1.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; see Section~\ref{sec:numerics}. A single polynomial can show the same effect: $p^4+3\equiv4\pmod{16}$ for every odd prime $p$, whereas $n^4+3$ is squarefree for a positive proportion of integers.

\subsection{What is taken from~\texorpdfstring{\OAI}{the manuscript of OpenAI} and what is new}\label{sec:credit}
The method is that of~\OAI. In the terminology of~\OAI, its geometric part consists of the balanced number-field factorization $\alpha^k\beta=\mu(n-\theta)$ and the paired analytic boxes~\cite[\S4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the bihomogeneous determinant cuts on the bicone~\cite[\S5]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the lattice coordinates~\cite[\S6]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the weighted Hilbert lower bounds from pair images~\cite[\S7]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and the curve alternatives~\cite[\S9]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, all fed into the affine counting theorem with adaptive auxiliary primes~\cite[\S3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. The large primes are then split between the direct-surface argument and the number-field argument. The number-field argument uses a finite parameter prescription~\cite[\S\S10--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. This is a rule that chooses the parameters of the determinant method on each short interval of values of $\log p/\log X$ (Definition~\ref{def:certificate}), together with a common-shift estimate~\cite[(10.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which bounds how much the thresholds $\delta_h$ can grow when both box exponents grow by the same amount (Lemma~\ref{lem:tangent}). Finally, \OAI{} deduces the density by a sieve transfer~\cite[\S2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, carries out the extension below the input scale for $x^4+1$~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and treats separable products and simultaneous values at integer arguments~\cite[Cor.~1.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. In~\OAI{} the large-prime estimate is stated and proved for $k=d-2$ and $4\le d\le8$. Our contributions are the following.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Every exponent, and every quartic.} We prove that, under Hypothesis~H, the results of~\OAI{} on which its large-prime estimate rests hold for every exponent $k\ge2$ and for primes $p$ with $p^k>X$ (Theorem~\ref{thm:H2}), and that its extension below the input scale~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} holds for every irreducible quartic (Theorem~\ref{thm:H3}). The proofs (Appendix~\ref{app:H2}) follow the arguments of~\OAI{} step by step, with new arguments for the few steps that use $k=d-2$, $p>X$ or $f=x^4+1$. Remark~\ref{rem:k-general} lists where $k$ enters, and the four steps that use $k=d-2$ or $d\le8$, all in~\cite[\S10 and App.~A]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, together with what replaces them. For instance, the Hilbert polynomial of~\cite[Lemma~5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} involves the binomial $\binom{d-2}{j-1}$, which counts linear relations, and the program of~\cite[App.~A]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} must be changed accordingly for general $k$ (Remark~\ref{rem:printed}).
\item \emph{Certificates for general $(d,k)$.} For each pair $(d,k)$ we run the parameter prescription of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} over every cell from $\eta=1$ to the stopping index (Section~\ref{sec:certificate}); the computations are in exact arithmetic, and the certificates are re-checked by a separate verifier (Section~\ref{sec:computations}).
\item \emph{No window.} The common-shift estimate~\cite[(10.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} holds only for ratios in a window, and in the larger degrees this window is the only obstruction to the certificate. We replace it by a slope bound that needs no window (Lemma~\ref{lem:tangent}); with it, $k_0(d)=\lfloor d/2\rfloor+3$ for $28\le d\le58$, against $k_0(58)=38$ with a window $[3/20,R]$ ($R=131/4$ for $d=58$).
\item \emph{Prime arguments.} For every pair $(d,k)$ in our range we extend the large-prime estimate below the input scale, as~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} does for $x^4+1$; the resulting density at primes for $x^4+1$ was first derived in~\cite{Vengy26a}. Theorem~\ref{thm:primes} and Corollary~\ref{cor:primes-all} then follow by sieve arguments in the style of~\cite{Reuss15} (Section~\ref{sec:proofs}), and Theorem~\ref{thm:simultaneous} by the argument of Section~\ref{sec:simultaneous}.
\item \emph{Large degrees.} For $d\ge401$ the computation is replaced by explicit bounds that verify the hypotheses of Theorem~\ref{thm:largeprime}, with a rigorous finite check at $d=401$ (Section~\ref{sec:tail}); with exact certificates for $59\le d\le400$, this gives $k\ge\lceil0.62\,d\rceil$ for all $d\ge8$. The same bounds, checked at other points or made uniform, give Theorem~\ref{thm:large-degrees}.
\end{enumerate}

\subsection{Comparison with earlier work}\label{sec:compare}
Browning's range $k\ge(3d+1)/4$~\cite{Browning11} comes from counting points on the surface $f(x)=yz^k$ by the determinant method; in the notation of~\OAI{}, it is the range in which the ``direct-surface'' argument alone suffices, namely $\eta(1-k\eta/d)<1/4$ at $\eta=1$, i.e.\ $k>3d/4$ (\OAI{} uses the slightly smaller threshold $2495/10000$). The number-field method of~\OAI{} handles the complementary range of large primes through the factorization of $n-\theta$ in $\Q(\theta)$, an idea that goes back to Heath-Brown's work on squarefree values of $n^2+1$~\cite{HB12} and was developed by Reuss~\cite{Reuss15} for $k=d-1$. Our results show that this method reaches $\lceil0.62\,d\rceil$ for all $d\ge8$, and the exponents $k_0(d)$ of Table~\ref{tab:full} for $8\le d\le58$ (Theorem~\ref{thm:integers}). For binomials, Heath-Brown's range $k\ge(5d+3)/9\approx0.56\,d$~\cite{HB13}, at integers and at primes, contains ours for all $8\le d\le4799$ except $d\in\{41,43,45,47\}$ and $49\le d\le58$, where $k=k_0(d)$ is one less than Heath-Brown's least exponent (Section~\ref{sec:remarks}); for $d\ge4800$, Theorem~\ref{thm:large-degrees}(a) goes below it, since $0.55<5/9$. At prime arguments, our $k=d-2$ results for $4\le d\le8$ lie below the ranges $k\ge d-1$ of Reuss~\cite{Reuss15} and $k\ge(3d+1)/4$ of Lapkova and Xiao~\cite{LX19}, and the cubic case of Helfgott~\cite{Helfgott14} is the $k=d-1$ case with $d=3$.

\subsection{Organization}
Section~\ref{sec:oai} quotes the results of~\OAI{} that we use and states their extensions, Theorems~\ref{thm:H2} and~\ref{thm:H3}. Section~\ref{sec:certificate} describes the finite certificate, proves the slope and surface lemmas, and records the computations. Section~\ref{sec:largeprime} proves the large-prime estimate for general $k$, including the extension below the input scale, and Section~\ref{sec:tail} proves it in large degrees, for $k=\lceil0.62\,d\rceil$ when $d\ge401$ and in the ranges of Theorem~\ref{thm:large-degrees}. Section~\ref{sec:proofs} proves Theorems~\ref{thm:integers}, \ref{thm:primes} and~\ref{thm:large-degrees} and Corollaries~\ref{cor:primes-all} and~\ref{cor:all-degrees}, and Section~\ref{sec:simultaneous} proves Theorem~\ref{thm:simultaneous}. Section~\ref{sec:numerics} gives numerical checks, Section~\ref{sec:remarks} discusses the limits of the method, Appendix~\ref{app:data} contains the full table and describes the ancillary files, and Appendix~\ref{app:H2} proves Theorems~\ref{thm:H2} and~\ref{thm:H3}.
\section{The results of~\texorpdfstring{\cite{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}{[OAI]} that we use}\label{sec:oai}

Throughout, except in Theorem~\ref{thm:H3}, $f\in\Z[x]$ is primitive and irreducible of degree $d\ge5$, with positive leading coefficient, and $k\ge2$ is an integer. Fix a root $\theta$ of $f$, put $K=\Q(\theta)$, let $\sigma_1,\dots,\sigma_d$ be the embeddings of $K$, and write $\theta_i=\sigma_i(\theta)$. As in~\cite[\S4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} we consider pairs $(n,p)$ with
\begin{equation}\label{eq:pairs}
 X<n\le2X,\qquad P\le p\le2P,\qquad p^k\mid f(n),\qquad P=X^\eta,\qquad b=d-k\eta,
\end{equation}
where $p$ is prime and, \emph{instead of the condition $p>X$ of~\OAI, we assume only $p^k>X$}. Cited Theorems~\ref{cit:affine}--\ref{cit:sieve} are quoted from~\OAI{} with notational changes and with some final sentences omitted. The last sentence of Cited Theorem~\ref{cit:hilbert} summarizes~\cite[\S7.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and we add the details that Appendix~\ref{app:H2} proves, for instance the polynomial form of the Hilbert function in Cited Theorem~\ref{cit:bicone}. Cited Theorem~\ref{cit:surface} is our formulation of the argument in~\cite[\S11.1 and the end of \S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. In~\OAI{}, Cited Theorems~\ref{cit:affine} and~\ref{cit:sieve} are stated in general. The others are stated under the standing assumptions $k=d-2$ and $p>X$ of~\cite[\S4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which are declared at the start of~\cite[\S\S4, 5.1, 10, 11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and inherited by~\cite[\S\S6, 7, 9]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and~\cite[\S\S10--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} also assume $4\le d\le8$. Theorem~\ref{thm:H2} below shows that, under Hypothesis~H, they hold under our assumptions. Numbering in brackets refers to~\OAI.

\begin{citedtheorem}[{\cite[Thm.~3.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, affine counting]\label{cit:affine}
Fix integers $1\le r\le N$, a degree bound $e_0$, a constant $C$, positive coordinate weights $\omega_l$, and positive numbers $\delta_1,\ldots,\delta_r$. For $X\ge2$, let $S\subseteq\Z^N$ satisfy $|z_l|\le CX^{\omega_l}$ for $z\in S$, and suppose $S$ lies on an algebraic set $Z$ of degree at most $e_0$ and dimension at most $r$. Assume the following uniform alternative. For every fixed degree bound $e$, each irreducible subvariety $A\subseteq Z$ defined over $\Q$, of degree at most $e$ and dimension $h>0$, meeting $S$, satisfies either $|S\cap A|\ll_{e,\alpha}X^\alpha$ for every fixed $\alpha>0$, or
\[
 H_A(T)\ge\frac{T^h}{h!\,\delta_h^h}-C_eT^{h-1}\qquad(T\ge1).
\]
The constants in these alternatives are uniform in $X,Z,S,A$. Put $E_h=\max_{h\le s\le r}\delta_s$. Then, for every $\eps>0$, $|S|\ll_\eps X^{E_1+\cdots+E_r+\eps}$. The implied constant depends only on the fixed data and the uniform constants in the hypotheses.
\end{citedtheorem}

\begin{citedtheorem}[{\cite[Lemma~4.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, balanced factorization]\label{cit:balanced}
There are a positive integer $\mu$ and a fixed finite list of integral ideals $\mathfrak c$ of $K$ with the following property. For all sufficiently large $X$, each pair $(n,p)$ as in~\eqref{eq:pairs} admits integral elements $\alpha,\beta\in\mathcal O_K$ and one ideal from the list such that
\[
 \alpha^k\beta=\mu(n-\theta),\qquad |N_{K/\Q}(\alpha)|=pN(\mathfrak c),
\]
and, for every embedding $\sigma_i$, $|\sigma_i(\alpha)|\asymp_{f,k} P^{1/d}$ and $|\sigma_i(\beta)/\mu|\asymp_{f,k} X/P^{k/d}$. We may select one representation for each $n$ under consideration. For a fixed ideal case and fixed $\alpha$, there are at most $d$ selected values of $n$.
\end{citedtheorem}

Writing $\alpha=\sum_j x_j\omega_j$ and $\beta=\sum_jy_j\omega_j$ in a fixed integral basis $\omega_0,\dots,\omega_{d-1}$ of $K$, and $a_i(x)=\sum_j\sigma_i(\omega_j)x_j$, $b_i(y)=\mu^{-1}\sum_j\sigma_i(\omega_j)y_j$, the selected points satisfy $a_i(x)^kb_i(y)=n-\theta_i$ with $|a_i(x)|\asymp X^{\eta/d}$ and $|b_i(y)|\asymp X^{b/d}$~\cite[(4.4)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Normalized chart variables $s,t$ and $z=1/n$ are as in~\cite[\S4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}.

\begin{citedtheorem}[{\cite[Lemma~4.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, paired boxes]\label{cit:paired}
Fix $0<w<1$ and an integer $M\asymp X^w$. Partition each of the $s$- and $t$-cubes into grid boxes of side $M^{-1}$. For the selected points in any fixed arithmetic and coordinate chart, the following hold uniformly.
\begin{enumerate}
\item The vector $t$ is locally an analytic function of $(s,z)$. Conversely, $s$ is locally given by boundedly many analytic branches in $(t,z)$.
\item The branches needed at a counted point extend to a neighborhood of fixed radius containing the corresponding grid base with last coordinate $z=0$. Derivatives of every fixed order are uniformly bounded there. For a fixed box in the $t$-cube, the relevant reverse branches are among at most $k^d$ branches continued to its grid base.
\item Every relevant box of either type has $O_{f,k}(1)$ partner boxes of the other type. In particular, there are $O_{f,k}(M^{d-1})$ relevant pairs of boxes.
\end{enumerate}
When $m=(d-1)w$, the last bound is $O_{f,k}(X^m)$.
\end{citedtheorem}

Let $\mathcal B\subset\C^{2d}$ be the scheme defined by $(a_i^kb_i)_{i=1}^d\in\operatorname{span}_\C\{(1)_i,(\theta_i)_i\}$, that is, by $d-2$ independent linear relations among the products $a_i^kb_i$, each of bidegree $(k,1)$, and let $\mathcal V\subset\mathbb P^{d-1}\times\mathbb P^{d-1}$ be the corresponding subvariety~\cite[\S5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}.

\begin{citedtheorem}[{\cite[Lemma~5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, the bicone]\label{cit:bicone}
The defining ideal of $\mathcal B$ is prime and is a complete intersection of $d-2$ equations of bidegree $(k,1)$. The dimension of $\mathcal V$ is $d$. For $A\ge k(d-2)-d+1$ and $B\ge0$, its bihomogeneous coordinate space in degree $(A,B)$ has dimension $R(A,B)+P(A,B)$, where $P$ is a polynomial of total degree at most $d-1$ depending only on $d$ and $k$, and
\[
 R(A,B)=\frac1{d!}\sum_{j=1}^{d-1}\binom dj\binom{d-2}{j-1}k^{j-1}A^{d-j}B^j.
\]
\end{citedtheorem}
Put $H(t)=d!\,R(1,t)$, $H_a(t)=(d-1)!\,(\partial_AR)(1,t)$ and $H_b(t)=(d-1)!\,(\partial_BR)(1,t)$. With $c_j=\binom dj\binom{d-2}{j-1}k^{j-1}$ one has
\begin{equation}\label{eq:H}
 H(t)=\sum_{j=1}^{d-1}c_jt^j,\qquad H_a(t)=\sum_{j=1}^{d-1}\frac{d-j}{d}c_jt^j,\qquad H_b(t)=\sum_{j=1}^{d-1}\frac jdc_jt^{j-1}
\end{equation}
\cite[(10.7)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}.

\begin{citedtheorem}[{\cite[Prop.~5.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, archimedean cuts]\label{cit:cuts}
Fix positive upper exponents $\eta_+,b_+$. Consider a paired box as in Cited Theorem~\ref{cit:paired}, with integer coordinates satisfying $|x_i|\ll X^{\eta_+/d}$ and $|y_i|\ll X^{b_+/d}$. Assume that its normalized chart variables have width $O(X^{-w})$, that $z=1/n=O(X^{-1})$, and that the forward and reverse analytic chart functions have the uniform derivative bounds of that lemma. Let $t_*,w>0$ be fixed rational numbers satisfying
\begin{equation}\label{eq:cut-conditions}
 w^{d-1}H(t_*)>\Bigl(\frac{(d+1)(\eta_++b_+t_*)}{d^2}\Bigr)^d,\qquad
 w^{d-2}\min\{H_a(t_*),H_b(t_*)\}>\Bigl(\frac{\eta_++b_+t_*}{d-1}\Bigr)^{d-1}.
\end{equation}
For sufficiently large $X$, the points in this box lie on a bounded number of bounded-degree algebraic sets of the following two types: a mixed hypersurface section of $\mathcal V$, whose bicone is a prime complete intersection with one additional equation of bidegree $(\lambda,s_0)$, where $\lambda,s_0\ge1$; or a set of biprojective dimension at most $d-2$. On returning to the affine equations $a_i^kb_i=n-\theta_i$, the corresponding dimensions are $d$ and at most $d-1$. All number and degree bounds are uniform over the boxes, $\eta$ and $X$.
\end{citedtheorem}

\begin{citedtheorem}[{\cite[Prop.~6.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, lattice boxes]\label{cit:lattice}
Let $\eta_+,b_+>0$ be fixed upper exponents with $|x_i|\ll X^{\eta_+/d}$ and $|y_i|\ll X^{b_+/d}$, and fix $0<w<1$ and $\tau>0$ with
\begin{equation}\label{eq:lattice-parameters}
 m=(d-1)w<\min(\eta_+,b_+),\qquad u=\frac{\eta_+-m}d,\qquad v=\frac{b_+-m}d.
\end{equation}
Use a prime $M\asymp X^w$ for the approximation grid of Cited Theorem~\ref{cit:paired}; such a prime exists by Bertrand's postulate. The paired boxes of Cited Theorem~\ref{cit:paired} can be grouped into finitely many ranges indexed by $j=\ell\tau$, $\ell\in\Z_{\ge0}$, with $j\le m/d$. The number of paired boxes in range $j$ is $O(X^{m-dj})$. For each paired box there are integral unimodular changes $x\leftrightarrow x'$ and $y\leftrightarrow y'$ such that all its selected points satisfy $|x'_i|\ll X^U$ and $|y'_i|\ll X^V$, where $U=u+j+\tau$ and $V=v+j+\tau$. The matrices of these changes and their inverses have entries bounded by a fixed power of $X$. All implied constants depend only on $f$, $k$, $w$ and the constants in $M\asymp X^w$ and in the bounds for $|x_i|$ and $|y_i|$; they are uniform in the boxes, the ranges, the charts and $X$.
\end{citedtheorem}

For an irreducible subvariety $Y$ of the affine equations $a_i^kb_i=n-\theta_i$ of dimension $2\le h\le d$, with $n$ nonconstant on $Y$ and with a nonempty open set where all $a_i\ne0$, \OAI{} constructs a pair image $Y_{\rm pair}$ and an irreducible polynomial $F_1(a_1,\dots,a_h,n)=\sum_Ia^If_I(n)$~\cite[\S7]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; positive rational weights $U$ and $V$ are given to the two coordinate blocks.

\begin{citedtheorem}[{\cite[Prop.~7.1 and \S7.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, weighted Hilbert bounds]\label{cit:hilbert}
For each nonzero coefficient polynomial $f_I$ define $\nu_{i,I}=\operatorname{ord}_{n-\theta_i}f_I$ and $e_i=\min_I(I_i+k\nu_{i,I})$, and put $D=\max_I\{U|I|+(kU+V)\deg f_I\}-U\sum_ie_i$. Then $D>0$, and the weighted filtered Hilbert function of the pair image satisfies
\[
 H_{Y_{\rm pair}}(T)=\frac{(kU+V)^{h-1}D}{U^hV^h}\,\frac{T^h}{h!}+O(T^{h-1}+1).
\]
This is a lower bound for $H_Y(T)$; for fixed weights and bounded degree of $Y$, all error constants are uniform, independently of the coefficients of its equations. If $Y$ is an irreducible subvariety of one of the sets produced by Cited Theorem~\ref{cit:cuts} and $\dim Y=d$, then $Y$ is one of the mixed affine components of Cited Theorem~\ref{cit:cuts} and $D=\lambda U+s_0V\ge U+V$; in every dimension $2\le h\le d-1$, $D\ge\min(U,V)$.
\end{citedtheorem}

Let $S$ be a selected set as in Cited Theorem~\ref{cit:balanced}, written in the coordinates of a lattice box of Cited Theorem~\ref{cit:lattice}. By Cited Theorem~\ref{cit:balanced}, a fixed $n$ contributes at most one point of $S$ and a fixed $x'$ contributes $O_{f,k}(1)$ points, and these bounds persist when $S$ is restricted to algebraic subsets~\cite[\S9]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}.

\begin{citedtheorem}[{\cite[Prop.~9.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, curve alternatives]\label{cit:curves}
Put $g=(d-1)(k-1)$ and $\delta_1(U,V)=\max\{U/2,\min(U,V/g)\}$. Fix a degree bound $E$, and let $C$ be a geometrically irreducible curve of degree at most $E$, defined over $\Q$, in the arithmetic variety $a_i^kb_i=n-\theta_i$ in the coordinates of Cited Theorem~\ref{cit:lattice}. For every $\eps>0$, either $|S\cap C|\ll_{f,k,E,\eps}X^\eps$, or its filtered Hilbert dimension, with weight $U$ on $x'$ and weight $V$ on $y'$, satisfies $H_C(T)\ge T/\delta_1(U,V)-O_{f,k,E}(1)$. The implied constants are uniform in the weights from a fixed compact subset of $(0,\infty)$ and in the integral coordinate changes.
\end{citedtheorem}
(In~\OAI{} the definition of $g$ has an extra term $\mathbf 1_{d=4}$, which uses a global exceptional set available only for quartics; for $d\ge5$ it is absent.)

\begin{citedtheorem}[{\cite[Prop.~2.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, sieve transfer]\label{cit:sieve}
Let $f\in\Z[x]$ be irreducible over $\Q$, of degree $d\ge2$, and let $k\ge2$. Suppose that $\rho_f(p^k)<p^k$ for every prime $p$. Write $f=scg$ with $s\in\{\pm1\}$, $c\in\N$ the positive content of $f$, and $g\in\Z[x]$ primitive with positive leading coefficient. Assume that
\[
 T_g(X):=\#\{n\in\Z:\ X<n\le2X,\ p^k\mid g(n)\text{ for some prime }p>X\}=o_{g,k}(X).
\]
Then $S_{f,k}(N)=c_{f,k}N+o_{f,k}(N)$, with $c_{f,k}>0$.
\end{citedtheorem}

\begin{citedtheorem}[after {\cite[\S11.1 and end of \S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}}, the direct-surface range]\label{cit:surface}
Suppose that $\eta(1-k\eta/d)\le2495/10000$, and that positive rational upper weights $b'\ge b$, $\eta'\ge\eta$, drawn from a fixed finite set, satisfy $\sqrt{b'\eta'/d}<0.4999$. Then the number of $n\in(X,2X]$ for which there is a prime $p\in[P,2P]$ with $p^k\mid f(n)$ and $p^k>X$ is $\ll_{f,k}X^{1-\delta}$ with $\delta=1/20000$, the implied constant depending also on the finite set of weights.
\end{citedtheorem}
In~\OAI{} this is proved by applying Cited Theorem~\ref{cit:affine} to the integer points $(n,f(n)/p^k,p)$ of the irreducible surface $f(x)=yz^k$, whose weighted Hilbert function is $\frac{D}{b'\eta'}\frac{T^2}{2}+O(T)$ with $D=\max\{d,b'+k\eta'\}$, so that the surface threshold is $\sqrt{b'\eta'/D}\le\sqrt{b'\eta'/d}$; the curve threshold is $1/2$, and a curve on which $p$ is constant contributes $O_f(1)$ points because $p^k>X$.

Our results are proved under the following hypothesis.

\begin{hypothesisH}
The manuscript~\OAI{} is correct: its results hold as stated, and its proofs are valid as written, under its standing assumptions ($k=d-2$ and $p>X$ in~\cite[\S\S4--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, also $4\le d\le8$ in~\cite[\S\S10--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and $f=x^4+1$ in~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}).
\end{hypothesisH}

We need the Cited Theorems beyond these standing assumptions, and~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} for every quartic. Both extensions follow from the arguments of~\OAI; we prove them in Appendix~\ref{app:H2}.

\begin{theorem}\label{thm:H2}
Assume Hypothesis~H. For every $d\ge5$, every integer $k\ge2$ and every primitive irreducible $f\in\Z[x]$ of degree $d$ with positive leading coefficient, Cited Theorems~\ref{cit:balanced}--\ref{cit:curves} and~\ref{cit:surface} hold as stated in this section, for pairs $(n,p)$ as in~\eqref{eq:pairs}.
\end{theorem}

\begin{theorem}\label{thm:H3}
Assume Hypothesis~H. For every primitive irreducible quartic $f\in\Z[x]$ with positive leading coefficient there is $\delta>0$ such that
\[
 \#\{n\in\Z:\ X<n\le2X,\ p^2\mid f(n)\text{ for some prime }X^{1-\eps_0}<p\le X\}\ll_fX^{1-\delta},\qquad\eps_0=10^{-6}.
\]
\end{theorem}

For $f=x^4+1$, Theorem~\ref{thm:H3} is part of~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. The proofs in Appendix~\ref{app:H2} use the arguments of~\OAI{}, which are valid under Hypothesis~H, and replace the steps of those arguments that use $k=d-2$, $p>X$ or $f=x^4+1$. The complete write-ups are in the ancillary files.

\begin{remark}[Where the exponent enters]\label{rem:k-general}
In the parts of~\OAI{} that we use for $d\ge5$ (\S\S2--7 and 9--11), the hypothesis $k=d-2$ (or the restriction $d\le8$) is used in the proofs only in \S10 and App.~A, namely in items~(viii)--(xi) below, which we replace. Everywhere else the exponent enters only through items~(i)--(vii), each of which is valid for every $k\ge2$. The hypothesis $p>X$ is used to exclude finitely many bad primes, to restrict the large-prime range to $\eta\ge1$~\cite[\S11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and, in the proofs of Cited Theorems~\ref{cit:balanced} and~\ref{cit:surface}, through the consequence $p^k>X$, which implies that each of the at most $d$ residue classes modulo $p^k$ of roots of $f$ meets $(X,2X]$ in at most one integer. (In the proof of~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the authors of~\OAI{} note the first and third of these uses in the proof of their Lemma~4.1.) Our additional range $1-\eps_0\le\eta<1$ is covered by the enlarged first cell (Section~\ref{sec:largeprime}). The exponent $k$ enters the arguments of~\OAI{} in the following places:
\begin{enumerate}[label=(\roman*)]
\item the factorization $\alpha^k\beta=\mu(n-\theta)$ and the size bounds of Cited Theorem~\ref{cit:balanced}, which follow from $N(\alpha)=pN(\mathfrak c)$, the unit theorem and $|n-\theta_i|\asymp X$;
\item the at most $k^d$ root branches in the reverse charts of Cited Theorem~\ref{cit:paired};
\item the bidegree $(k,1)$ of the $d-2$ relations defining $\mathcal B$, and hence the Hilbert series $(1-z_1^kz_2)^{d-2}/((1-z_1)^d(1-z_2)^d)$ and the leading form $R(A,B)$, whose binomial $\binom{d-2}{j-1}$ comes from the number $d-2$ of relations;
\item the scaling $(N_0,L_0)\mapsto c^k(N_0,L_0)$ under $a\mapsto ca$, the exponents $e_i=\min_I(I_i+k\nu_{i,I})$, the saturated bidegree $\lambda=l+ks_0-\sum_ie_i$ in~\cite[\S5.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and the fibres $a\mapsto ca$, $b\mapsto c^{-k}b$;
\item the weight $kU+V$ of the products $a_i^kb_i$, the degree $kA+B$ in the complete intersection at weighted infinity, and the identity $D=\lambda U+s_0V$ in~\cite[\S7]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026};
\item the identity $\prod_i(s-\tau_i)^{k-1}\mid n'(s)$ giving $\deg n\ge1+d(k-1)$ and $g=(d-1)(k-1)$, and the bound $\deg n\le k+1$ for $n$ as a polynomial in the rational coordinates, in~\cite[\S9]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026};
\item the weighted degree $D=\max\{d,b'+k\eta'\}$ of the surface $f(x)=yz^k$, and the step that $f(x)=y(x)z(x)^k$ with $f$ squarefree forces $z$ to be constant, which uses $k\ge2$, in~\cite[\S11.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026};
\item the bound ``$b+\eta\le3$'' at the end of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which holds exactly when $(k-1)\eta\ge d-3$, so for $k=d-2$ and $\eta\ge1$ but not in general (it fails at $(d,k,\eta)=(20,12,3/2)$), although the bound that~\OAI{} deduces from it still holds for $\eta\ge1$; it is replaced by Lemma~\ref{lem:surface} below;
\item the monotonicity of $\phi_d(\eta)=\eta(1-k\eta/d)$ for $\eta\ge1$ in~\cite[\S10.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, proved there from $\phi_d'(\eta)\le(4-d)/d$, which uses $k=d-2$; it is replaced by Lemma~\ref{lem:coverage}, valid for $k\ge d/2$;
\item the finite computations of~\cite[\S10 and App.~A]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}: the parameter certificate, run there with $k=d-2$, and the endpoint inequalities for the common-shift estimate, checked there for $2\le k\le6$ and $2\le h\le k+2$, which is the needed range $2\le h\le d$ only when $k=d-2$. We redo the certificate for each $(d,k)$ in Section~\ref{sec:certificate}, where the common-shift estimate and its endpoint inequalities are replaced by Lemma~\ref{lem:tangent}, which is valid for every ratio $v/u$;
\item the deduction of~\cite[(10.9)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} from $\mathrm{gap}>1/1000$, which uses $d\tau<1/1000$, valid for $d\le8$; it is replaced by the cell condition~\eqref{eq:Cstar} of Theorem~\ref{thm:largeprime}, which condition~\ref{C:gap} of Definition~\ref{def:certificate} implies through Lemma~\ref{lem:cert-Cstar}.
\end{enumerate}
The quartic-only parts of~\OAI{} (\S6.3, \S8, the case $d=4$ of \S\S9 and~11, and its ``mode~Q'', the variant of the parameter certificate for $d=4$ that uses them) are not used for $d\ge5$; for $d=4$ they enter only through Proposition~\ref{prop:quartic} and Theorem~\ref{thm:H3}. The list above records where $k$ enters the statements. The ancillary write-ups behind Appendix~\ref{app:H2} also list every step of the proofs in which $k$ appears.
\end{remark}

\begin{remark}[Independent checks]\label{rem:checks}
The account in Remark~\ref{rem:k-general} was checked independently in three ways. First, we went through~\cite[\S\S2--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and examined each appearance of $k$, $d-k$, $b$ and $\eta$. Second, we checked the proofs in~\cite[\S5]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} (bicone cuts) and~\cite[\S7]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} (pair images) for general $k$, with exact computer algebra in small cases (Appendix~\ref{app:data}). For eight pairs $(d,k)$ with $5\le d\le7$ and $2\le k\le4$ we checked the complete-intersection property and the bigraded Hilbert series of Cited Theorem~\ref{cit:bicone}, and the saturation of the ideal with respect to $\prod_ia_i$; together with the torus argument below this gives primeness, which was also confirmed directly for $d=5$. In 24 cases we checked the extraction of the polynomial $C(a,b)$ of~\cite[(5.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, with the same saturation check for the resulting components. In 14 cases with $h=2,3$ and $h=d=5$ we checked the weighted Hilbert series behind Cited Theorem~\ref{cit:hilbert}. Third, we proved the primeness and the Hilbert function in Cited Theorem~\ref{cit:bicone} independently for all $k\ge1$, using the fine grading by $g(a^\alpha b^\beta)=\alpha-k\beta\in\Z^d$: in multidegree $(g,B)$ the quotient by the relations is $\C[s,t]_{B-|m(g)|}$ with $m(g)_i=\max(0,\lceil-g_i/k\rceil)$, each $a_i$ is a nonzerodivisor, and the ideal becomes linear on the torus.
 Finally, each part of the proofs of Theorems~\ref{thm:H2} and~\ref{thm:H3} was checked separately against the text of~\OAI, with small exact computations (Hilbert functions, the degree bounds of Cited Theorem~\ref{cit:curves}, the finite conditions of the enlarged quartic cell).
\end{remark}
\section{The finite parameter certificate}\label{sec:certificate}

We state the certificate of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} for a general exponent, with free cell width and parameters, and the three lemmas that replace the parts of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} that depend on $k=d-2$. The common-shift estimate~\cite[(10.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which~\OAI{} proves for ratios in a window, is replaced by the slope bound of Lemma~\ref{lem:tangent}, which holds for all $U,V>0$.

\subsection{Thresholds and the slope bound}
Let $d\ge5$ and $2\le k\le d-1$. For $U,V,D>0$ and $h\ge2$ put
\[
 \Psi_h(U,V;D)=\frac{UV}{\bigl((kU+V)^{h-1}D\bigr)^{1/h}},\qquad g=(d-1)(k-1),
\]
and~\cite[(10.3)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}
\begin{equation}\label{eq:thresholds}
\begin{gathered}
 \delta_d=\Psi_d(U,V;U+V),\qquad \delta_h=\Psi_h(U,V;\min(U,V))\quad(2\le h\le d-1),\\
 \delta_1=\max\Bigl\{\frac U2,\min\Bigl(U,\frac Vg\Bigr)\Bigr\},
\end{gathered}
\end{equation}
and $E_h(U,V)=\max_{h\le s\le d}\delta_s(U,V)$. For $h\ge2$, $(a,b)\in\{(1,0),(0,1),(1,1)\}$ and $t>0$ put
\[
 N_{h,a,b}(t)=t\Bigl(1+\frac1t-\frac{h-1}h\,\frac{k+1}{k+t}-\frac1h\,\frac{a+b}{a+bt}\Bigr),\qquad
 D_{h,a,b}(t)=\frac{N_{h,a,b}(t)}{\bigl((k+t)^{h-1}(a+bt)\bigr)^{1/h}}.
\]
Let $\bar D_d(t)=D_{d,1,1}(t)$ and $\bar D_h(t)=\max(D_{h,1,0}(t),D_{h,0,1}(t))$ for $2\le h\le d-1$. For $U,V>0$ let $\bar D_1=\max(1/2,\sigma)$, where $\sigma=1$ if $U<V/g$, $\sigma=1/g$ if $U>V/g$, and $\sigma=\min(1,1/g)$ if $U=V/g$.

\begin{lemma}\label{lem:tangent}
Let $U,V>0$, put $t=V/U$, and let $s\ge0$. Then $\delta_h(U+s,V+s)\le\delta_h(U,V)+s\,\bar D_h(t)$ for $2\le h\le d$, and $\delta_1(U+s,V+s)\le\delta_1(U,V)+s\,\bar D_1$. Consequently
\[
 \sum_{h=1}^dE_h(U+s,V+s)\le\sum_{h=1}^dE_h(U,V)+s\,S(t),\qquad S(t)=\sum_{h=1}^d\max_{h\le r\le d}\bar D_r(t),
\]
with $\bar D_1$ in place of $\bar D_1(t)$.
\end{lemma}

\begin{proof}
For $a,b\ge0$ with $a+b>0$ put $q_{a,b}(U,V)=UV/(aU+bV)$ and $F_{h,a,b}(U,V)=UV/((kU+V)^{h-1}(aU+bV))^{1/h}$. The Hessian of $q_{a,b}$ is $-2ab(aU+bV)^{-3}\begin{psmallmatrix}V^2&-UV\\-UV&U^2\end{psmallmatrix}$, so $q_{a,b}$ is concave. Since $F_{h,a,b}=q_{k,1}^{(h-1)/h}q_{a,b}^{1/h}$, each $F_{h,a,b}$ is concave and positively homogeneous of degree one~\cite[proof of Prop.~10.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Hence, along the half-line $s\mapsto(U+s,V+s)$, $s\ge0$, it lies below its tangent at $s=0$, whose slope is its derivative in the direction $(1,1)$. By homogeneity that derivative is $f(t)+(1-t)f'(t)$ with $f(t)=F_{h,a,b}(1,t)$, and direct differentiation gives $D_{h,a,b}(t)$. The thresholds are maxima of these branches: $\delta_d=F_{d,1,1}$ and $\delta_h=\max(F_{h,1,0},F_{h,0,1})$ for $2\le h\le d-1$, because the denominator contains $\min(U,V)$. Taking the larger slope over both branches, active or not, gives the bound for $\delta_h$. For $\delta_1$, the function $\min(U,V/g)$ is concave, and at $(U+s,V+s)$ it is at most the piece active at $(U,V)$, evaluated at $(U+s,V+s)$, which equals $\min(U,V/g)+s\sigma$ (when $U=V/g$ this uses $s\ge0$); with $U/2$ this gives the bound with $\bar D_1$. Finally $E_h=\max_{r\ge h}\delta_r$, so $E_h(U+s,V+s)\le E_h(U,V)+s\max_{r\ge h}\bar D_r$, and summing over $h$ gives the claim.
\end{proof}

\subsection{The certificate}
Let $\eps_0=10^{-6}$ and $G_0=100000$, and for rational $y\ge0$ and an integer $e\ge1$ let $\mathrm{up}_e(y)$ be the least number $r/G_0$, $r\ge1$ an integer, with $(r/G_0)^e>y$.

\begin{definition}\label{def:certificate}
Fix an integer $K_0\ge1$ and a rational $\tau>0$. A \emph{cell} is an interval $[\eta_-,\eta_+]\subset(0,d/k)$; put $b_-=d-k\eta_+$ and $b_+=d-k\eta_-$. The cell \emph{passes} if there are positive rationals $t_*$ and $w$ such that:
\begin{enumerate}[label=(C\arabic*)]
\item\label{C:cuts} the two inequalities~\eqref{eq:cut-conditions} hold for $(t_*,w)$;
\item\label{C:m} with $m=(d-1)w$: $0<m<1$ and $m<\min(\eta_-,b_-)$;
\item\label{C:uv} with $u=(\eta_+-m)/d$ and $v=(b_+-m)/d$: $u,v>0$;
\item\label{C:gap} there are rational upper bounds $\widehat\delta_h\ge\delta_h(u,v)$ and $\widehat D_h\ge\bar D_h(v/u)$, $2\le h\le d$, such that, with $\widehat\delta_1=\delta_1(u,v)$, $\widehat D_1=\bar D_1$ and $\widehat S=\sum_h\max_{r\ge h}\widehat D_r$,
\[
 \mathrm{gap}:=1-m-\sum_{h=1}^d\max_{h\le s\le d}\widehat\delta_s\ >\ \max\Bigl(\frac1{1000},\ d\tau+\max\Bigl(0,\Bigl(\frac md+\tau\Bigr)\bigl(\widehat S-d\bigr)\Bigr)\Bigr).
\]
\end{enumerate}
The \emph{certificate succeeds} for $(d,k)$ (with $K_0$ and $\tau$) if every cell $[z/K_0,(z+1)/K_0]$ with $K_0\le z<z_d$ passes, where $z_d$ is the least $z\ge K_0$ with
\begin{equation}\label{eq:stop}
 \frac z{K_0}\Bigl(1-\frac{kz}{dK_0}\Bigr)<\frac{2495}{10000},
\end{equation}
and if the \emph{enlarged first cell} $[1-\eps_0,(K_0+1)/K_0]$ passes as well.
\end{definition}

In the computations, $\widehat\delta_h$ is $\mathrm{up}_h$ of $\delta_h(u,v)^h$, and $\widehat D_h$ is the largest, over the branches of $\delta_h$, of $\mathrm{up}_h$ of $D_{h,a,b}(v/u)^h$, with $0$ for a branch with $N_{h,a,b}\le0$. Only the exact inequalities matter, so any rule for choosing $t_*$ and $w$ may be used. Two rules occur below. Rule~P is the prescription of~\cite[Prop.~10.1 and (10.8)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}: $t_*$ is the first minimizer of $(\eta_++b_+t)^d/H(t)$ over $t\in\{i/50:1\le i<500\}$ and $w=\mathrm{up}_{d-1}(x)$ with $x=((d+1)(\eta_++b_+t_*)/d^2)^d/H(t_*)$. Rule~Q chooses $t_*$ on the same grid by a floating-point minimization of the same function, and takes for $w$ the larger of the least grid points $r/G_0$ satisfying the first and the second inequality of~\eqref{eq:cut-conditions}. The changes from~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} are: the exponent $k$ is general; the parameters $K_0$ and $\tau$ are free (\OAI{} takes $K_0=3000$ and $\tau=1/50000$); the window $3/20\le v/u\le5$ of~\cite[(10.5)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} is dropped, the shift being handled by Lemma~\ref{lem:tangent}; and the bound $\mathrm{gap}>d\tau$, which is the content of~\cite[(10.9)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} (there deduced from $\mathrm{gap}>1/1000$ and $d\le8$), is required explicitly. The enlarged first cell is taken from~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. If the ratio $v/u$ lies in a window $[3/20,R]$ at whose endpoints the inequalities $0\le N_{h,a,b}<((k+t)^{h-1}(a+bt))^{1/h}$ of~\OAI{} hold, then every slope is below $1$ by concavity, so $\widehat S\le d$ and~\ref{C:gap} reduces to $\mathrm{gap}>\max(1/1000,d\tau)$; thus the certificate with such a window in place of Lemma~\ref{lem:tangent}, as in~\cite[(10.5)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, implies the present one.

\subsection{The direct-surface weights and coverage}

\begin{lemma}\label{lem:surface}
Let $1\le k\le d$, let $e=10^{-4}$, and for $1\le\eta\le d/k$ put $b=d-k\eta$, $b'=e(\lfloor b/e\rfloor+1)$ and $\eta'=e(\lfloor\eta/e\rfloor+1)$. If $b\eta/d\le2495/10000$, then $\sqrt{b'\eta'/d}<4999/10000$. The same holds for the extra pair $(b',\eta')=(e,d/k+e)$, which covers $d/k\le\eta<d/k+e$.
\end{lemma}

\begin{proof}
We have $b<b'\le b+e$ and $\eta<\eta'\le\eta+e$, so $b'\eta'\le b\eta+e(b+\eta)+e^2$. For $\eta\ge1$, $b+\eta=d-(k-1)\eta\le d-k+1\le d$. Hence $b'\eta'/d\le 2495/10000+e+e^2/d<0.2497<(0.4999)^2$. For the extra pair, $b'\eta'/d=e/k+e^2/d<0.2496$. All the weights lie in a finite set.
\end{proof}

This is the replacement required in Remark~\ref{rem:k-general}(viii).

\begin{lemma}\label{lem:coverage}
If $k\ge d/2$, then $\phi_d(\eta)=\eta(1-k\eta/d)$ is nonincreasing on $[1,d/k]$. Consequently every $\eta\in[1-\eps_0,d/k]$ lies either in one of the cells $[z/K_0,(z+1)/K_0]$ with $K_0\le z<z_d$, or in the enlarged first cell $[1-\eps_0,(K_0+1)/K_0]$, or in the range $\phi_d(\eta)\le2495/10000$.
\end{lemma}

\begin{proof}
$\phi_d'(\eta)=1-2k\eta/d\le1-2k/d\le0$ for $\eta\ge1$. The cells $[z/K_0,(z+1)/K_0]$, $K_0\le z<z_d$, and the enlarged first cell cover $[1-\eps_0,z_d/K_0]$; and for $\eta\ge z_d/K_0$ monotonicity gives $\phi_d(\eta)\le\phi_d(z_d/K_0)<2495/10000$.
\end{proof}

\subsection{The computations}\label{sec:computations}

\begin{proposition}\label{prop:computations}
The certificate of Definition~\ref{def:certificate} succeeds in each of the following cases:
\begin{enumerate}[label=(\alph*)]
\item $8\le d\le58$ and $k=k_0(d)$ as in Table~\ref{tab:full}, with $K_0=3000$ and $\tau=1/50000$;
\item $(d,k)=(d,d-2)$ with $5\le d\le8$, with $K_0=3000$ and $\tau=1/50000$;
\item $59\le d\le400$ and $k=\lceil 31d/50\rceil$, with $K_0=300$ and $\tau=1/(1000d)$.
\end{enumerate}
In every case $d/(2(1-\eps_0))\le k\le3d/4$.
\end{proposition}

This is a finite computation in exact rational arithmetic, carried out by the programs in the ancillary files (Appendix~\ref{app:data}); each cell involves finitely many comparisons of rational numbers, and no floating point enters any decision. Case~(a) was computed with Rule~P and again with Rule~Q; cases~(b) and~(c) with Rule~Q only. For every case computed with Rule~Q, the per-cell data $(t_*,w,\widehat\delta_d,\dots,\widehat\delta_1,\widehat D_d,\dots,\widehat D_1,\mathrm{gap},\widehat S)$ were written out and re-checked by a separately written verifier, which shares no code with the two certificate programs and does no search: it checks the admissibility of the parameters, the coverage and the stopping condition~\eqref{eq:stop}, both inequalities~\eqref{eq:cut-conditions}, conditions~\ref{C:m}--\ref{C:gap}, and every threshold and slope bound against its defining inequality. In all cells computed, $\widehat S\le0.54\,d$, so the slope term in~\ref{C:gap} never contributes. The least value of $\mathrm{gap}$ minus the right-hand side of~\ref{C:gap} is $0.0009$ in case~(a) (at $d=45$), $0.00486$ in case~(b) and $0.135$ in case~(c). Our program for the certificate with the window also reproduces Table~1 of~\OAI{} (the case $k=d-2$, $4\le d\le8$, with the window $[3/20,5]$ and the quartic mode of~\OAI{} for $d=4$) exactly: stopping indices $5124,4084,3552,3226,3003$ and least gaps $191/100000$, $293/50000$, $321/2500$, $23177/100000$, $31683/100000$.

\begin{remark}\label{rem:printed}
Written for $k=d-2$, the program of~\cite[App.~A]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} computes the coefficients of $H$ as $\binom dj\binom{k}{j-1}k^{j-1}$; this equals $c_j=\binom dj\binom{d-2}{j-1}k^{j-1}$ of Cited Theorem~\ref{cit:bicone} because $k=d-2$ there, so it is correct within the scope of~\OAI. Our certificates use $c_j$ as in Cited Theorem~\ref{cit:bicone}, whose binomial $\binom{d-2}{j-1}$ was checked independently (Remark~\ref{rem:checks}). With $\binom k{j-1}$ in place of $\binom{d-2}{j-1}$ the certificate would be weaker: for $(d,k)=(8,5)$, 85 of the 873 cells fail.
\end{remark}
\section{The large-prime estimate for general exponents}\label{sec:largeprime}

\begin{theorem}\label{thm:largeprime}
Assume Hypothesis~H. Let $d\ge5$ and let $k\ge2$ be an integer with $d/(2(1-\eps_0))\le k\le3d/4$. Fix an integer $K_0\ge1$ and a rational $\tau>0$, and suppose that each cell $[z/K_0,(z+1)/K_0]$ with $K_0\le z<z_d$ (with $z_d$ as in~\eqref{eq:stop}) and the enlarged first cell $[1-\eps_0,(K_0+1)/K_0]$ admit positive rationals $t_*,w$ satisfying~\ref{C:cuts}, \ref{C:m} and~\ref{C:uv}, and
\begin{equation}\label{eq:Cstar}
 m-d(s-\tau)+\sum_{h=1}^dE_h(u+s,v+s)<1\qquad\text{for all }s\in[\tau,\,m/d+\tau].
\end{equation}
Let $f\in\Z[x]$ be primitive and irreducible of degree $d$ with positive leading coefficient. Then there is $\delta=\delta_f>0$ such that
\begin{equation}\label{eq:largeprime}
 \#\{n\in\Z:\ X<n\le2X,\ p^k\mid f(n)\text{ for some prime }p>X^{1-\eps_0}\}\ll_fX^{1-\delta},\qquad\eps_0=10^{-6}.
\end{equation}
\end{theorem}

For $k=d-2$, $5\le d\le8$ and primes $p>X$, this is~\cite[Prop.~1.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; for $f=x^4+1$, $k=2$ and $X^{1-\eps_0}<p\le X^{3/2+\eps_0}$ it is~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}.

\begin{proof}
For large $X$, $0<f(n)\ll_fX^d$ for $X<n\le2X$, so $p^k\mid f(n)$ forces $p\ll_fX^{d/k}$. Cover the primes $p\in(X^{1-\eps_0},C_fX^{d/k}]$ by $O_f(\log X)$ dyadic intervals $[P,2P]$, truncating at the ends, and for each interval choose one qualifying prime for each qualifying $n$. Put $\eta=\log P/\log X$ and $b=d-k\eta$; thus $1-\eps_0\le\eta\le d/k+O_f(1/\log X)$. Since $k\ge2$ and $\eps_0<1/2$, every prime considered satisfies $p^k\ge X^{2-2\eps_0}>X$, and for large $X$ it exceeds every fixed bad prime. By Theorem~\ref{thm:H2}, Cited Theorems~\ref{cit:balanced}--\ref{cit:curves} and~\ref{cit:surface} therefore apply to these pairs. We show that each interval contributes $\ll X^{1-\delta_1}$ for a fixed $\delta_1>0$; summing over the $O(\log X)$ intervals then gives~\eqref{eq:largeprime} with any $\delta<\delta_1$.

Since $d/(2k)\le1-\eps_0$, $\phi_d(\eta)=\eta(1-k\eta/d)$ is nonincreasing on $[1-\eps_0,\infty)$; since $k\le3d/4$, $\phi_d(\eta)\ge\phi_d(1)=1-k/d\ge1/4>2495/10000$ for $1-\eps_0\le\eta\le1$. Hence $\phi_d(\eta)\le2495/10000$ forces $\eta>1$.

\emph{The direct-surface range.} If $\eta(1-k\eta/d)\le2495/10000$, then $\eta>1$, Lemma~\ref{lem:surface} supplies weights $b'\ge b$, $\eta'\ge\eta$ from a finite set with $\sqrt{b'\eta'/d}<0.4999$, including the overshoot $d/k\le\eta<d/k+e$, and Cited Theorem~\ref{cit:surface} gives the bound $X^{1-\delta_1}$.

\emph{The number-field range.} Otherwise, by Lemma~\ref{lem:coverage}, $\eta$ lies in one of the cells $[\eta_-,\eta_+]$ of the hypothesis; let $t_*,w$ be its parameters. We follow~\cite[\S11.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Let $m,u,v$ be as in~\ref{C:m} and~\ref{C:uv}. By Cited Theorem~\ref{cit:balanced}, after choosing one of boundedly many arithmetic cases, the chosen inputs correspond injectively (up to $O_f(1)$) to integer points $(x,y)\in\Z^{2d}$ with $|x_i|\ll X^{\eta_+/d}$ and $|y_i|\ll X^{b_+/d}$ satisfying $a_i(x)^kb_i(y)=n-\theta_i$. Take a prime $M\asymp X^w$ in Cited Theorems~\ref{cit:paired} and~\ref{cit:lattice}; there are $O(X^m)$ relevant pairs of boxes, and the analytic chart conditions of Cited Theorem~\ref{cit:cuts} hold. By~\ref{C:cuts}, the cut conditions~\eqref{eq:cut-conditions} hold, so by Cited Theorem~\ref{cit:cuts} the points in each pair of boxes lie on boundedly many sets of bounded degree, of affine dimension $d$ (mixed components) or at most $d-1$. By~\ref{C:m}, $m<\min(\eta_-,b_-)\le\min(\eta_+,b_+)$, so Cited Theorem~\ref{cit:lattice} applies: the pairs of boxes fall into boundedly many ranges $j=\ell\tau\le m/d$, range $j$ containing $O(X^{m-dj})$ pairs, and in each pair the points have coordinates $|x'_i|\ll X^U$, $|y'_i|\ll X^V$ with $U=u+j+\tau$, $V=v+j+\tau$.

Apply Cited Theorem~\ref{cit:affine} to the points of one pair of boxes, with $N=2d$, $r=d$, weights $U$ on $x'$ and $V$ on $y'$, and $\delta_h=\delta_h(U,V)$ from~\eqref{eq:thresholds}. Its hypothesis is verified as in~\cite[\S11.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}: let $A$ be an irreducible subvariety, defined over $\Q$, of bounded degree and dimension $h>0$, meeting the points. If $n$ is constant on $A$, then $A$ contains at most one selected point, since one representation is selected for each $n$ (Cited Theorem~\ref{cit:balanced}); if $A$ lies in some hyperplane $a_i=0$, then $n=\theta_i\notin\Z$ on $A$ and $A$ contains no selected point. Otherwise, for $h\ge2$, Cited Theorem~\ref{cit:hilbert} gives $H_A(T)\ge(kU+V)^{h-1}D\,T^h/(U^hV^hh!)-O(T^{h-1}+1)$ with $D\ge U+V$ if $h=d$ and $D\ge\min(U,V)$ if $h\le d-1$, which is the Hilbert hypothesis of Cited Theorem~\ref{cit:affine} with $\delta_h(U,V)=\Psi_h(U,V;D)$ as in~\eqref{eq:thresholds} (note that $\Psi_h$ is decreasing in $D$); and for $h=1$ Cited Theorem~\ref{cit:curves} gives either $X^\eps$ points or $H_A(T)\ge T/\delta_1(U,V)-O(1)$. All constants are uniform. Hence each pair of boxes in range $j$ contains $\ll_\eps X^{\sum_hE_h(U,V)+\eps}$ points.

Put $s=j+\tau$, so that $s\in[\tau,m/d+\tau]$. The contribution of range $j$ is therefore $\ll_\eps X^{m-dj+\sum_hE_h(U,V)+\eps}=X^{m-d(s-\tau)+\sum_hE_h(u+s,v+s)+\eps}$. The left-hand side of~\eqref{eq:Cstar} is continuous in $s$, so by~\eqref{eq:Cstar} its maximum $c_{\rm cell}$ over $[\tau,m/d+\tau]$ is less than $1$; taking $\eps<1-c_{\rm cell}$ and summing over the boundedly many ranges, arithmetic cases and charts gives $X^{1-\delta_1}$ for the interval. There are finitely many cells, so $\delta_1$ can be taken uniform.
\end{proof}

\begin{lemma}\label{lem:cert-Cstar}
If a cell passes in the sense of Definition~\ref{def:certificate}, then~\eqref{eq:Cstar} holds for it. In particular, if $d/(2(1-\eps_0))\le k\le3d/4$ and the certificate succeeds for $(d,k)$ with $K_0$ and $\tau$, the hypotheses of Theorem~\ref{thm:largeprime} hold.
\end{lemma}

\begin{proof}
Let $s\in[\tau,m/d+\tau]$ and $j=s-\tau\in[0,m/d]$. By Lemma~\ref{lem:tangent} and the upper bounds $\widehat\delta_h$ and $\widehat D_h$, $\sum_hE_h(u+s,v+s)\le\sum_h\widehat E_h+s\widehat S$ with $\widehat E_h=\max_{r\ge h}\widehat\delta_r$, so the left-hand side of~\eqref{eq:Cstar} is at most $m+\sum_h\widehat E_h+\tau\widehat S+j(\widehat S-d)\le1-\mathrm{gap}+d\tau+\max(0,(m/d+\tau)(\widehat S-d))$, which is less than $1$ by~\ref{C:gap}.
\end{proof}

For quartics we use the quartic geometry of~\OAI{} directly.

\begin{proposition}\label{prop:quartic}
Assume Hypothesis~H. Let $f\in\Z[x]$ be primitive and irreducible of degree $4$ with positive leading coefficient. Then~\eqref{eq:largeprime} holds with $k=2$.
\end{proposition}

\begin{proof}
For primes $p>X$ this is~\cite[Prop.~1.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and for $X^{1-\eps_0}<p\le X$ it is Theorem~\ref{thm:H3}.
\end{proof}

\begin{remark}\label{rem:H3}
For $f=x^4+1$ and primes $X^{1-\eps_0}<p\le X$, Proposition~\ref{prop:quartic} is part of~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. For a general quartic, Theorem~\ref{thm:H3} (Appendix~\ref{app:H2}) supplies this range: the proof of~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} in that range uses no property of $x^4+1$ that other irreducible quartics lack, and its uses of $p>X$ go through for $p^2>X^{2-2\eps_0}>X$. The finite conditions for the enlarged first quartic cell (with $\eta_-=1-\eps_0$, $\eta_+=3001/3000$, $t_*=1/2$ and $w=24809/100000$ in mode~$\mathsf Q$) depend only on $(d,k)=(4,2)$ and the parameters, not on $f$; they are checked in~\cite[App.~A.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and the endpoint condition at $k=2$ in~\cite[App.~A]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and all of them again by an exact computation in the ancillary files (\texttt{h2/quartic\_cell\_check.py}).
\end{remark}
\section{The large-prime estimate in large degrees}\label{sec:tail}

Throughout this section $d\ge5$, $k$ is an integer with $d/(2(1-\eps_0))\le k\le3d/4$, and $\kappa=k/d$. For $U,V>0$ put $q(U,V)=UV/(kU+V)$ and $A(U,V)=(kU+V)/U$. We verify the hypotheses of Theorem~\ref{thm:largeprime} with the parameters of each cell given by Lemma~\ref{lem:params}, and with Lemma~\ref{lem:shiftS} in place of Lemma~\ref{lem:tangent}: first in general (Proposition~\ref{prop:reduction}), then by a finite check that passes to all larger $d$ (Lemma~\ref{lem:monotone}, Propositions~\ref{prop:tail} and~\ref{prop:table}), and finally by explicit bounds that are uniform in $d$ (Theorem~\ref{thm:asym-tail}).

\begin{lemma}\label{lem:shiftS}
Let $V\ge U>0$ and $s\ge0$, and put $t=V/U$, $A=A(U,V)$, $\Sigma'(A)=A^{1/2}+\sum_{h=2}^dA^{1/h}$ and $D_q(t)=(t^2+k)/(k+t)^2$. Then
\[
 \sum_{h=1}^dE_h(U+s,V+s)\le(U+s)+\bigl(q(U,V)+s\,D_q(t)\bigr)\,\Sigma'(A).
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:thresholds}, $\delta_h=q\cdot A_h^{1/h}$ with $A_h=(kU+V)/\min(U,V)$ for $2\le h\le d-1$ and $A_d=(kU+V)/(U+V)$. Along $s\mapsto(U+s,V+s)$ we have $V+s\ge U+s$. For $h\le d-1$, $A_h(U+s,V+s)=(k(U+s)+V+s)/(U+s)$ has $s$-derivative $(U-V)/(U+s)^2\le0$, so it is at most $A$; and $A_d(U+s,V+s)\le k\le A$, since $(k-1)(V+s)\ge0$. Hence $\delta_h(U+s,V+s)\le q(U+s,V+s)A^{1/h}$ for $2\le h\le d$. As $A\ge1$, $A^{1/r}$ is nonincreasing in $r$, so $E_h(U+s,V+s)\le q(U+s,V+s)A^{1/h}$ for $h\ge2$, and $E_1\le\delta_1+E_2$ with $\delta_1(U+s,V+s)\le U+s$. Finally $q$ is concave and positively homogeneous of degree one, with derivative $(V^2+kU^2)/(kU+V)^2=D_q(t)$ in the direction $(1,1)$; since $s\ge0$, $q(U+s,V+s)\le q(U,V)+s\,D_q(t)$.
\end{proof}

For a cell $[\eta_-,\eta_+]$ put $B=1-\kappa\eta_-$, so that $b_+=dB$, and
\begin{gather*}
 t_*=\frac{\eta_+}B,\qquad c_1=2+\log(\kappa\eta_+),\qquad c_2=2+\log B,\qquad c^+=\max(c_1,c_2,0),\\
 W=\frac B{\kappa d}\exp\Bigl(\max\Bigl(\frac{c_1}{d-1},\frac{c_2}{d-2}\Bigr)\Bigr).
\end{gather*}

\begin{lemma}\label{lem:params}
Suppose $t_*\le d-1$ and $c_1\ge1$, and let $w$ be rational with $(1+1/(2d))W\le w\le(1+1/d)W$. Then both inequalities~\eqref{eq:cut-conditions} hold for $(t_*,w)$, and $m=(d-1)w$ satisfies $B/\kappa\le m\le\bar m:=(B/\kappa)\exp(c^+/(d-2))$.
\end{lemma}

\begin{proof}
All coefficients of $H$ are positive, so the term $j=d-1$ gives $H(t)\ge dk^{d-2}t^{d-1}$ and $H_a(t)\ge k^{d-2}t^{d-1}$, and $H_b(t)\ge(d-1)k^{d-2}t^{d-2}\ge k^{d-2}t^{d-1}$ for $t\le d-1$. Write $(d+1)(\eta_++b_+t)/d^2=(1+1/d)\,Bt\,(1+\eta_+/(dBt))$ and use $d\log(1+1/d)\le1$ and $d\log(1+\eta_+/(dBt))\le\eta_+/(Bt)$; this gives, for $t=t_*$,
\[
 \frac1{d-1}\log\frac{\bigl((d+1)(\eta_++b_+t)/d^2\bigr)^d}{dk^{d-2}t^{d-1}}\le\log\frac B{\kappa d}+\frac{1+\eta_+/(Bt)+\log(B\kappa t)}{d-1}=\log\frac B{\kappa d}+\frac{c_1}{d-1}.
\]
In the same way, with $(d-1)\log(d/(d-1))\le1$,
\[
 \frac1{d-2}\log\frac{\bigl((\eta_++b_+t)/(d-1)\bigr)^{d-1}}{k^{d-2}t^{d-1}}\le\log\frac B{\kappa d}+\frac{c_2}{d-2}.
\]
Hence $(1+1/(2d))W$ exceeds the least admissible values of $w$ in both inequalities, which therefore hold strictly. For $m$: $(d-1)(1+1/d)/d=1-1/d^2$ gives $m\le\bar m$, and $m\ge((d-1)/d)(B/\kappa)(1+c_1/(d-1))\ge B/\kappa$ when $c_1\ge1$.
\end{proof}

For a cell, with $B$ and $\bar m$ as above, put $U_\infty=\eta_+-B/\kappa$, $\mathrm{dq}_\infty=U_\infty B/(\kappa U_\infty+B)$, $\Phi_\infty=1-B/\kappa-\mathrm{dq}_\infty$, $R_1=\bar m-B/\kappa$, $a=\kappa+B/(\eta_+-\bar m)$ and
\[
 r_4(d)=\frac1d\Bigl[2\sqrt{ad}+(\log(ad)-1)(ad)^{1/3}+(e-1)\log(ad)\log d\Bigr].
\]

\begin{proposition}\label{prop:reduction}
Assume Hypothesis~H. Let $k>e^3$, fix an integer $K_0\ge1$ and a rational $\tau>0$, and in each needed cell (the regular cells $[z/K_0,(z+1)/K_0]$ with $K_0\le z<z_d$, where $z_d$ is defined by~\eqref{eq:stop}, and the enlarged first cell $[1-\eps_0,(K_0+1)/K_0]$) take $(t_*,w)$ as in Lemma~\ref{lem:params}. Suppose that every needed cell satisfies
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*]
\item\label{R1} $c_1\ge1$ and $t_*\le d-1$;
\item\label{R2} $\bar m<\min(1,\eta_-,b_-)$;
\item\label{R3} $d\vartheta_-\ge1$, where $\vartheta_-=(B-\bar m/d)/(\eta_+-B/\kappa)$;
\item\label{R4} $1/d+D_q(1+r_4(d))\le1$ for every $\vartheta\in[\vartheta_-,\vartheta_+]$, where $\vartheta_+=B/(\eta_+-\bar m)$ and $D_q=(\vartheta^2+\kappa/d)/(\kappa+\vartheta)^2$;
\item\label{R5} $G_{\rm lb}:=\Phi_\infty-R_1-\eta_+/d-\mathrm{dq}_\infty\,r_4(d)>d\tau$.
\end{enumerate}
Then the hypotheses of Theorem~\ref{thm:largeprime} hold for $(d,k,K_0,\tau)$, and so~\eqref{eq:largeprime} holds for every $f$ as in that theorem.
\end{proposition}

\begin{proof}
In each cell take $(t_*,w)$ as in Lemma~\ref{lem:params}, and put $U^*=\eta_+-m$, $\nu=B-m/d$, so that $u=U^*/d$ and $v=\nu$; write $dq:=d\,q(u,v)=U^*\nu/(\kappa U^*+\nu)$. If $v\ge u$, Lemma~\ref{lem:shiftS} bounds the left-hand side of~\eqref{eq:Cstar}, for $s\in[\tau,m/d+\tau]$, by
\[
 m-d(s-\tau)+(u+s)+(q+sD_q)\Sigma'=\bigl(m+u+q\Sigma'+d\tau\bigr)+s\bigl(1+D_q\Sigma'-d\bigr).
\]
It therefore suffices, besides $m<\min(1,\eta_-,b_-)$ and $v\ge u$, that
\[
 \text{(T4)}\quad 1+D_q\Sigma'\le d,\qquad\qquad \text{(T5)}\quad G:=1-m-u-q\Sigma'>d\tau.
\]
We bound the terms of $G$. The function $dq$ is decreasing in $m$ and increasing in $\nu$, and $m\mapsto1-m-dq(m,B-m/d)$ is decreasing; with $B/\kappa\le m\le\bar m$ this gives $1-m-dq\ge\Phi_\infty-R_1$.
Next $u\le\eta_+/d$, and $q\Sigma'=dq\,(1+\rho_d)$ with $\rho_d=d^{-1}[A^{1/2}+\sum_{h=2}^d(A^{1/h}-1)-1]$. Here $A\ge k>e^3$, so with $L=\log A\ge3$ and $h_0=\lceil L\rceil$, bounding $A^{1/h}-1$ by $A^{1/3}$ for $3\le h\le h_0$, using $e^x-1\le(e-1)x$ on $[0,1]$ for $h>h_0$ and $\sum_{h>h_0}1/h\le\log d$, we get $\rho_d\le d^{-1}[2\sqrt A+(L-1)A^{1/3}+(e-1)L\log d]$. Since $A=k+\nu d/U^*\le ad$, we get $\rho_d\le r_4(d)$.
Altogether $G\ge G_{\rm lb}$, so~\ref{R5} gives (T5). For (T4), $D_q\Sigma'=dD_q(1+\rho_d)$ with $\vartheta=\nu/U^*\in[\vartheta_-,\vartheta_+]$, so~\ref{R4} gives (T4). Finally~\ref{R1} gives (C1) by Lemma~\ref{lem:params}, \ref{R2} gives (C2), and~\ref{R3} gives $v\ge u$ and (C3), since $v/u=d\vartheta\ge d\vartheta_-$.
\end{proof}

\begin{lemma}\label{lem:monotone}
Let $1/(2(1-\eps_0))<\kappa_0<3/4$ and $K_0\ge1$, and let $D$ be an integer with $D\ge1/(3/4-\kappa_0)$, $\kappa_0D>e^3$, $\log(\kappa_0D)>5/2$ and $(\log(\kappa_0D)-1)(\log D-1)>1$. Take $\tau=1/(1000d)$. Suppose that~\ref{R1}--\ref{R5}, read as conditions on $(d,\kappa)$ and evaluated at $d=D$, hold for every cell of the $\kappa_0$-cover (the regular cells with $\eta_-(1-\kappa_0\eta_-)\ge2495/10000$, and the enlarged first cell) and every $\kappa\in[\kappa_0,\min(\kappa_0+1/D,\kappa_z)]$, where $\kappa_z=(1-\tfrac{2495}{10000}\tfrac{K_0}z)\tfrac{K_0}z$ for the cell $[z/K_0,(z+1)/K_0]$ and $\kappa\le\kappa_0+1/D$ for the enlarged cell. Then for every $d\ge D$ and $k=\lceil\kappa_0d\rceil$, conditions~\ref{R1}--\ref{R5} hold for every needed cell.
\end{lemma}

\begin{proof}
For $d\ge D$ we have $\kappa=\lceil\kappa_0d\rceil/d\in[\kappa_0,\kappa_0+1/D]$, $k\ge\kappa_0d\ge d/(2(1-\eps_0))$, $k\le\kappa_0d+1\le3d/4$ and $k\ge\kappa_0D>e^3$, and a regular cell is needed at $d$ only while $\kappa\le\kappa_z$. For fixed $\kappa$ and cell, $\bar m$ decreases in $d$, hence so do $R_1$ and $a$; $\vartheta_+$ decreases and $\vartheta_-$ increases; $\eta_+/d$ decreases; $r_4(d)$ decreases in $d$ and increases in $a$, because $\log(ad)>5/2$ and $(\log(ad)-1)(\log d-1)>1$, as $a\ge\kappa\ge\kappa_0$ and $d\ge D$; and $D_q$ decreases in $d$ and, for $\vartheta\ge1/d$, increases in $\vartheta$. The quantities $t_*$, $c_1$, $\Phi_\infty$ and $\mathrm{dq}_\infty$ do not depend on $d$, $b_-=d(1-\kappa\eta_+)$ increases, and $d\tau=10^{-3}$ for every $d$. So each condition at $d$ follows from the same condition at $D$.
\end{proof}

\begin{proposition}\label{prop:tail}
Assume Hypothesis~H. Let $d\ge401$, $k=\lceil31d/50\rceil$, and let $f\in\Z[x]$ be primitive and irreducible of degree $d$ with positive leading coefficient. Then~\eqref{eq:largeprime} holds.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:reduction} and Lemma~\ref{lem:monotone} with $\kappa_0=31/50$, $D=401$ and $K_0=300$ (here $\kappa_0D>248$), it suffices to check~\ref{R1}--\ref{R5} at $d=401$ for every cell of the $\kappa_0$-cover and every $\kappa$ in its range. The finite check is done in exact rational interval arithmetic, with outward rounding to the grid $2^{-200}$, with series enclosures of $\exp$ and $\log$ (Taylor with remainder, and $\operatorname{artanh}$ after range reduction) and integer-root enclosures of $n$-th roots; the $\kappa$-range of each cell is split into four parts. It confirms~\ref{R1}--\ref{R4} (with $v/u\ge76$ in~\ref{R3}) and~\ref{R5} with $G_{\rm lb}\ge0.0426$, the least value occurring at the enlarged first cell. A second program, which shares no code with the first, works in decimal arithmetic with directed rounding (using the correctly rounded $\exp$ and $\log$ of the decimal library) and divides the $\kappa$-ranges more finely; it confirms the same conditions, with $G_{\rm lb}\ge0.0437$. Proposition~\ref{prop:reduction} then gives~\eqref{eq:largeprime}.
\end{proof}

\begin{proposition}\label{prop:table}
Assume Hypothesis~H. Let $d\ge D$ and $k=\lceil\kappa_0d\rceil$, where the pair $(\kappa_0,D)$ is one of $(3/5,400)$, $(29/50,700)$, $(14/25,1900)$, $(11/20,4800)$ and $(27/50,46000)$, and let $f$ be as in Proposition~\ref{prop:tail}. Then~\eqref{eq:largeprime} holds.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:monotone} applies with $K_0=300$, and $K_0=1000$ for $\kappa_0=27/50$; its conditions on $D$ hold, since $D\ge400>1/(3/4-\kappa_0)$ and $\kappa_0D\ge240$. The finite check at $d=D$, done by the two programs of Proposition~\ref{prop:tail} with $\kappa_0$, $K_0$ and the number of $\kappa$-parts as parameters (the second through a parametrized copy), passes in every case, with the following least values of $G_{\rm lb}$ (the number of parts into which the first program splits each $\kappa$-range is in parentheses; the second uses six):
\begin{center}
\begin{tabular}{ccccc}
$\kappa_0$ & $D$ & $K_0$ & first program & second program\\\hline
$0.60$ & $400$ & $300$ & $0.005093$ $(4)$ & $0.006336$\\
$0.58$ & $700$ & $300$ & $0.001853$ $(4)$ & $0.002590$\\
$0.56$ & $1900$ & $300$ & $0.001650$ $(6)$ & $0.001650$\\
$0.55$ & $4800$ & $300$ & $0.001096$ $(6)$ & $0.001096$\\
$0.54$ & $46000$ & $1000$ & $0.001077$ $(6)$ & $0.001077$
\end{tabular}
\end{center}
Proposition~\ref{prop:reduction} then gives~\eqref{eq:largeprime}.
\end{proof}

\begin{theorem}\label{thm:asym-tail}
Assume Hypothesis~H. Let $0<\eps\le1/5$, let $d\ge85/\eps^2$ and $k=\lceil(4-2\sqrt3+\eps)d\rceil$, and let $f$ be as in Proposition~\ref{prop:tail}. Then~\eqref{eq:largeprime} holds.
\end{theorem}

\begin{proof}
Put $\kappa_*=4-2\sqrt3=0.5358\ldots$, $K_0=\lceil8/\eps\rceil$ and $\tau=1/(dK_0)$, so that $d\tau\le\eps/8$. Then $\kappa\in[\kappa_*+\eps,3/4]$, $\kappa_*>1/(2(1-\eps_0))$, $k\le0.7359\,d+1\le3d/4$ and $k\ge\kappa_*\cdot2125>e^3$, since $d\ge85/\eps^2\ge2125$. We check~\ref{R1}--\ref{R5} for every needed cell, by bounds that are uniform in $\kappa$, in the cell and in $d\ge2000$, except for the last step, which uses $d\ge85/\eps^2$.

A needed regular cell satisfies $\eta_-(1-\kappa\eta_-)\ge2495/10000$, so $x=\kappa\eta_-$ satisfies $x(1-x)\ge0.2495\,\kappa_*>0.1337066$ and hence $x<0.84102$; for the enlarged cell $\kappa\eta_-\le3/4$; and always $\kappa\eta_-\ge\kappa_*(1-\eps_0)>0.535897$ and $\kappa\eta_+<0.86$. Hence $B\in[0.15898,0.464103]$, $B/\kappa=1/\kappa-\eta_-<0.866027$, $c_1=2+\log(\kappa\eta_+)\in[1.376,1.850]$, $c_2\le1.233$, $c^+\le1.850$ and $t_*=\eta_+/B<10.1$, which gives~\ref{R1}. Next $\bar m\le0.866027\,e^{1.85/1998}<0.8669<\min(1,\eta_-)$ and $b_-=d(1-\kappa\eta_+)\ge0.14\,d>\bar m$, which gives~\ref{R2}, and $R_1\le0.866027(e^{1.85/(d-2)}-1)\le1.61/d$, since $d(e^{1.85/(d-2)}-1)$ decreases in $d$. Further $U_\infty=\eta_++\eta_--1/\kappa\in[0.133972,1.30813]$, $\eta_+-\bar m=U_\infty-R_1\ge0.133167$, $a=\kappa+B/(\eta_+-\bar m)<4.24$ and $\vartheta_-\ge(0.15898-0.0005)/1.30813>0.12$, which gives~\ref{R3}. With $\vartheta\le\vartheta_+<3.48513$ we get $D_q\le(1+\kappa/\vartheta)^{-2}+1/(\kappa d)<0.75215$. Let $\rho(d)$ be $r_4(d)$ with $a$ replaced by $4.24$; then $r_4(d)\le\rho(d)$, $\rho$ decreases for $d\ge2000$, and $\rho(2000)<0.23320$, so $1/d+D_q(1+r_4(d))<0.9281$, which is~\ref{R4}.

For~\ref{R5}, $\Phi_\infty$ increases in $\eta_-$ and decreases in $\eta_+$, with $\partial\Phi_\infty/\partial\eta_+=-B^2/(\kappa U_\infty+B)^2\ge-1$, and it equals the function $g_\infty(\eta)$ of Remark~\ref{rem:asym} when $\eta_-=\eta_+=\eta$; hence $\Phi_\infty\ge g_\infty(\eta_-)-(\eta_+-\eta_-)$. The numerator of $g_\infty$ is at least $1-(4-\kappa)^2/12=(\kappa-\kappa_*)(4+2\sqrt3-\kappa)/12>0.559508\,\eps$, and $\kappa^2\eta_-\le0.630765$, so $g_\infty(\eta_-)>0.8870\,\eps$. For a regular cell $\eta_+-\eta_-\le\eps/8$. For the enlarged cell $\eta_+-\eta_-\le\eps/8+\eps_0$, and either $\eps\ge10^{-4}$, so that $\eps_0\le\eps/100$, or $\eps<10^{-4}$, in which case $g_\infty(1-\eps_0)\ge(2-1/\kappa_*)^2-3\eps_0>0.0179$, as $g_\infty'\le3$. In all cases $\Phi_\infty>0.752\,\eps$. Finally $\mathrm{dq}_\infty=(\kappa/B+1/U_\infty)^{-1}<0.52107$ and $\eta_+/d\le1.605/d$, and $\sqrt d\,\rho(d)$ decreases for $d\ge2000$, so $\rho(d)<10.43/\sqrt d$. Hence $G_{\rm lb}>0.752\,\eps-5.507/\sqrt d>0.154\,\eps>d\tau$ for $d\ge85/\eps^2$, which is~\ref{R5}, and Proposition~\ref{prop:reduction} gives~\eqref{eq:largeprime}.
\end{proof}

\begin{remark}\label{rem:asym}
As $d\to\infty$ with $\kappa$ and $\eta$ fixed, the parameters of Lemma~\ref{lem:params} give $m\to(1-\kappa\eta)/\kappa$, and $G_{\rm lb}$ tends to the value of $\Phi_\infty$ at $\eta_-=\eta_+=\eta$, which is
\[
 g_\infty(\eta)=\frac{3\kappa^2\eta^2+\kappa^2\eta-4\kappa\eta+1}{\kappa^2\eta},\qquad g_\infty(1)=\frac{(2\kappa-1)^2}{\kappa^2}.
\]
As a quadratic in $\eta$, the numerator has discriminant $\kappa^2(\kappa^2-8\kappa+4)$, which is negative exactly when $\kappa>4-2\sqrt3\approx0.536$. At $\kappa=31/50$ the minimum of $g_\infty$ on the cell range is $0.1498$, attained at the left end $\eta=1-\eps_0$. For $1/2<\kappa\le4-2\sqrt3$ the numerator is at most $0$ at $\eta=(4-\kappa)/(6\kappa)\in[1.077,1.167]$, which lies in a needed cell for every $K_0$; as $\Phi_\infty$ is at most the minimum of $g_\infty$ over the cell, \ref{R5} fails for that cell, for every $d$ and every cell width. So the route of this section cannot reach $\kappa\le4-2\sqrt3$; whether the certificate itself, with exact thresholds in place of Lemma~\ref{lem:shiftS}, can go lower is not addressed. The constants in Theorem~\ref{thm:asym-tail} are far from sharp: at $d=\lceil85/\eps^2\rceil$ and $K_0=\lceil8/\eps\rceil$ the second program finds $G_{\rm lb}$ between $1.5\,\eps$ and $1.9\,\eps$ for $\eps=0.01,0.02,0.05,0.1,0.2$, against the $\eps/8$ needed.
\end{remark}
\section{Proofs of Theorems~\ref{thm:integers}, \ref{thm:primes} and~\ref{thm:large-degrees} and Corollaries~\ref{cor:primes-all} and~\ref{cor:all-degrees}}\label{sec:proofs}

\subsection{Integer arguments}
\begin{proof}[Proof of Theorem~\ref{thm:integers}]
Let $f$ be irreducible of degree $d\ge8$ and $k\ge k_1(d)$. If $\rho_f(\ell^k)=\ell^k$ for some prime $\ell$, then $\ell^k\mid f(n)$ for every $n$, so $S_{f,k}(X)=0$ and $c_{f,k}=0$. Otherwise write $f=scg$ as in Cited Theorem~\ref{cit:sieve}. For $d\le400$, Proposition~\ref{prop:computations} and Lemma~\ref{lem:cert-Cstar} show that the hypotheses of Theorem~\ref{thm:largeprime} hold for $(d,k_1(d))$, so~\eqref{eq:largeprime} holds for $g$ with the exponent $k_1(d)$; for $d\ge401$ this is Proposition~\ref{prop:tail}. Since $p^k\mid g(n)$ implies $p^{k_1(d)}\mid g(n)$, this gives
\[
 T_g(X)\le\#\{n:\ X<n\le2X,\ p^{k_1(d)}\mid g(n)\text{ for some prime }p>X^{1-\eps_0}\}\ll_gX^{1-\delta},
\]
so the hypothesis of Cited Theorem~\ref{cit:sieve} holds, and that theorem gives $S_{f,k}(X)=c_{f,k}X+o(X)$.
\end{proof}

\subsection{Prime arguments}
We use the form of the Brun--Titchmarsh inequality due to Montgomery and Vaughan~\cite{MV73}. For $1\le q<y$ and $\gcd(a,q)=1$,
\begin{equation}\label{eq:BT}
 \pi(x+y;q,a)-\pi(x;q,a)\le\frac{2y}{\varphi(q)\log(y/q)}.
\end{equation}

\begin{proposition}\label{prop:sieve-primes}
Let $f\in\Z[x]$ be irreducible of degree $d\ge2$ and let $k\ge2$. Write $f=scg$ as in Cited Theorem~\ref{cit:sieve}. Suppose that for some fixed $\eps_1\in(0,1/2)$,
\begin{equation}\label{eq:prime-tail}
 T^{(\eps_1)}_g(X):=\#\{n:\ X<n\le2X,\ \ell^k\mid g(n)\text{ for some prime }\ell>X^{1-\eps_1}\}=o\Bigl(\frac X{\log X}\Bigr).
\end{equation}
Then $S^*_{f,k}(X)=\cstar_{f,k}\pi(X)+o(\pi(X))$.
\end{proposition}

\begin{proof}
If $\rho^*_f(\ell^k)=\varphi(\ell^k)$ for some $\ell$, then $\ell^k\mid f(p)$ for every prime $p\ne\ell$, so $S^*_{f,k}(X)\le1$ and $\cstar_{f,k}=0$. Assume from now on that $\rho^*_f(\ell^k)<\varphi(\ell^k)$ for all $\ell$. Let $\mathcal P_0$ be the finite set of primes dividing $c\cdot\operatorname{lead}(g)\cdot\operatorname{disc}(g)$. For $\ell\notin\mathcal P_0$ we have $\ell^k\mid f(n)\iff\ell^k\mid g(n)$, and the roots of $g$ modulo $\ell$ lift uniquely by Hensel's lemma, so $\rho_g(\ell^k)=\rho_g(\ell)\le d$ and $\rho^*_f(\ell^k)\le d$. Since $g$ is irreducible of degree $\ge2$, $f(p)\ne0$ for every $p$. It suffices to show
\[
 S^*_{f,k}(2X)-S^*_{f,k}(X)=\cstar_{f,k}\bigl(\pi(2X)-\pi(X)\bigr)+o(X/\log X),
\]
since summing over dyadic ranges then gives the claim.

Fix $Y\ge\max\mathcal P_0$ and put $Q_Y=\prod_{\ell\le Y}\ell^k$. For primes $p>Y$, whether $\ell^k\nmid f(p)$ holds for all $\ell\le Y$ depends only on $p\bmod Q_Y$, and by the Chinese remainder theorem exactly $\prod_{\ell\le Y}(\varphi(\ell^k)-\rho^*_f(\ell^k))$ reduced classes modulo $Q_Y$ are admissible. By the prime number theorem in arithmetic progressions to the fixed modulus $Q_Y$,
\[
 M_Y(X):=\#\{X<p\le2X:\ \ell^k\nmid f(p)\ \forall\ell\le Y\}=\cstar_Y\bigl(\pi(2X)-\pi(X)\bigr)+o_Y(X/\log X),
\]
with $\cstar_Y=\prod_{\ell\le Y}(1-\rho^*_f(\ell^k)/\varphi(\ell^k))$. Moreover
\[
 0\le M_Y(X)-\bigl(S^*_{f,k}(2X)-S^*_{f,k}(X)\bigr)\le\sum_{\ell>Y}\#\{X<p\le2X:\ \ell^k\mid g(p)\}+O(1).
\]
We split the sum over $\ell$.

(i) $\ell^k\le X^{1/2}$. By~\eqref{eq:BT} with $q=\ell^k$, $y=X$ and at most $d$ classes,
\[
 \sum_{\ell>Y,\ \ell^k\le X^{1/2}}\#\{X<p\le2X:\ \ell^k\mid g(p)\}\le\frac{4dX}{\log X}\sum_{\ell>Y}\frac1{\varphi(\ell^k)}\le\frac{8d\,Y^{1-k}X}{\log X}.
\]

(ii) $\ell^k>X^{1/2}$ and $\ell\le X^{1-\eps_1}$. Dropping primality, $\#\{X<n\le2X:\ \ell^k\mid g(n)\}\le d(X/\ell^k+1)$, and
\[
 \sum_{\substack{\ell^k>X^{1/2}\\ \ell\le X^{1-\eps_1}}}d\Bigl(\frac X{\ell^k}+1\Bigr)\ll X\cdot X^{-(k-1)/(2k)}+\pi(X^{1-\eps_1})\ll X^{3/4}+X^{1-\eps_1},
\]
which is $o(X/\log X)$.

(iii) $\ell>X^{1-\eps_1}$. This contributes at most $T^{(\eps_1)}_g(X)=o(X/\log X)$.

Hence $S^*_{f,k}(2X)-S^*_{f,k}(X)=\cstar_Y(\pi(2X)-\pi(X))+O(Y^{1-k}X/\log X)+o_Y(X/\log X)$. Since $\rho^*_f(\ell^k)\le d$ for $\ell\notin\mathcal P_0$ and $\sum_\ell d/\varphi(\ell^k)<\infty$, $\cstar_Y\to\cstar_{f,k}$ as $Y\to\infty$; letting $X\to\infty$ and then $Y\to\infty$ proves the claim. The product $\cstar_{f,k}$ converges absolutely and is positive, its factors being positive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:primes}]
By Proposition~\ref{prop:sieve-primes} it suffices to prove~\eqref{eq:prime-tail} with $\eps_1=\eps_0$, and since $\ell^k\mid g(n)$ implies $\ell^{k'}\mid g(n)$ for $k'\le k$, it suffices to do so for the least admissible exponent. In case~(a) with $d=4$, this is Proposition~\ref{prop:quartic}. In case~(a) with $5\le d\le8$, and in case~(b) with $d\le400$, Proposition~\ref{prop:computations} and Lemma~\ref{lem:cert-Cstar} show that the hypotheses of Theorem~\ref{thm:largeprime} hold for $(d,d-2)$, respectively $(d,k_1(d))$, and Theorem~\ref{thm:largeprime} gives~\eqref{eq:prime-tail} with the bound $X^{1-\delta}$; in case~(b) with $d\ge401$, Proposition~\ref{prop:tail} gives the same bound.
\end{proof}

\begin{remark}\label{rem:logpower}
The error term in Theorem~\ref{thm:primes} can be improved to $O_A(\pi(X)(\log X)^{-A})$ for every $A>0$, as in~\cite{Reuss15}, by Möbius inversion over squarefree $q$ with the exponent $k$:
\begin{itemize}
\item for $q\le(\log X)^B$, apply Siegel--Walfisz to the moduli $q^k$, which gives the main term up to a tail $\ll(\log X)^{-B(k-1)+\eps}$;
\item for $(\log X)^B<q$ with $q^k\le X^{1/2}$, apply~\eqref{eq:BT} with $\rho_g(q^k)\ll q^\eps$;
\item for $q^k>X^{1/2}$ with $q\le X^{1-\eps_0}$, apply the trivial bound;
\item for $q>X^{1-\eps_0}$, either $q$ has a prime factor $\ell>X^{1-\eps_0}$, covered by~\eqref{eq:largeprime}, or $q$ has a divisor $q'\in(X^{(1-\eps_0)/2},X^{1-\eps_0}]$ with $q'^k\mid g(p)$, covered by the trivial bound; each $p$ is counted at most $\tau(g(p))\ll X^{\eps}$ times.
\end{itemize}
(Siegel--Walfisz cannot be applied directly to the modulus $Q_Y$ above when $Y$ grows like a power of $\log X$; this is why the truncated Möbius inversion is used.)
\end{remark}

\subsection{All degrees at prime arguments}
\begin{proof}[Proof of Corollary~\ref{cor:primes-all}]
By Proposition~\ref{prop:sieve-primes} it suffices to verify~\eqref{eq:prime-tail} for some fixed $\eps_1>0$, for the primitive part $g$ of $f$ (irreducible, of degree $d$, positive leading coefficient). Note that $\ell^k\mid g(n)$ with $g(n)\ne0$ forces $\ell^k\ll X^d$.

\emph{Case $k\ge d+1$.} Then $\ell\ll X^{d/k}\le X^{d/(d+1)}$, so for $\eps_1<1/(d+1)$ the set in~\eqref{eq:prime-tail} is empty for large $X$.

\emph{Case $k=d$.} This case is due to Uchiyama~\cite{Uchiyama72} (see~\cite[\S1]{HB13}); we include the short argument for use in Section~\ref{sec:simultaneous}. Write $g(n)=m\ell^d$ with $0<m\ll X^{d\eps_1}$ and $\ell>X^{1-\eps_1}$. For fixed $m$, the pairs $(n,\ell)$ are integer points with $|n|,|\ell|\ll X$ on the curve $C_m:g(x)=my^d$. This curve is absolutely irreducible: $g$ has a simple root $\theta$, so $y^d-g(x)/m$ is Eisenstein at the prime $(x-\theta)$ of $\overline\Q[x]$. If $d=2$, completing the square turns $C_m$ into $u^2-(4am)y^2=\Delta$ with $\Delta\ne0$; this has $O_g(\log X)$ solutions with $|u|\ll X$, uniformly in $m$ (Pell-type classes if $4am$ is not a square, a factorization of $\Delta$ otherwise). If $d\ge3$, Bombieri and Pila~\cite{BombieriPila89} give $\ll_{d,\eps}X^{1/d+\eps}$ integer points, uniformly in the coefficients. Summing over $m$ gives $\ll X^{1/2+(d+1)\eps_1+\eps}$, which is $o(X/\log X)$ for small $\eps_1$.

\emph{Case $k=d-1\ge2$.} This is the theorem of Reuss~\cite[Theorem~1]{Reuss15}; if $f$ has a fixed $(d-1)$-th power prime divisor, both sides are $O(1)$. We record the tail bound established in its proof; Section~\ref{sec:simultaneous} needs it too. Reuss~\cite[Lemma~3 and \S\S3--6]{Reuss15} proves that the number of triples $(n,a,b)$ with $n\sim X$, $a\sim A$ squarefree and $a^{d-1}b=g(n)$ is $\ll X^{1-\eps'}$, uniformly for $A\gg X^{1-\delta}$, for every irreducible $g$ of degree $d\ge3$ (for $B\ll X^{1-\delta}$ through Heath-Brown's bound for curves, and for $A,B\in[X^{1-\delta},X^{1+\delta}]$ through~\cite[\S\S3--6]{Reuss15}; the monic assumption implicit there is removed by passing to $c_g^{d-1}g(y/c_g)$ with $c_g=\operatorname{lead}(g)$, which maps $(n,a,b)$ to $(c_gn,a,c_g^{d-1}b)$). Taking $a=\ell$ prime gives~\eqref{eq:prime-tail} for $\eps_1\le\delta$.

\emph{Case $4\le d\le8$, $k\ge d-2$.} This is Theorem~\ref{thm:primes}(a).

\emph{Case $d\ge9$, $k=d-2$.} Here $k\ge(3d+1)/4$, so this case lies in the range of~\cite{LX19}; we give the short argument. We use the following lemma of Browning~\cite[Lemma~2]{Browning11}, in the form stated in~\cite[Lemma~3.3 and (3.2)]{LX19}. For a nonzero $g\in\Z[x]$ of degree $d$, an integer $k\ge2$, real numbers $B_1,B_2,B_3\ge2$ and $\eps>0$, the number of integer solutions of $g(x)=yz^k$ with $B_1/2\le x<B_1$, $B_2/2\le y<B_2$ and $B_3/2\le z<B_3$ is
\[
 \ll_{d,k,\eps}(B_1B_2B_3)^\eps\,W\bigl(W+B_1B_3^{-k}+B_3^{1/d}\bigr),\qquad
 W=\exp\Bigl(\Bigl(\frac{\log B_1\,\log B_2\,\log B_3}{\log T}\Bigr)^{1/2}\Bigr),
\]
where $T=\max(B_1^d,B_2B_3^k)$. For $B_1\asymp X$, $B_3\asymp P=X^\eta$ and $B_2\asymp X^d/P^k$ we have $T\asymp X^d$ and $W=X^{\sqrt{\eta(1-k\eta/d)}+o(1)}$, as in~\cite[\S3.1]{LX19}. For $k=d-2$ and $d\ge9$ we have $d/(2k)\le9/14$, so $\eta(1-k\eta/d)$ is decreasing on $[9/14,d/k]$ and at most $(1-\delta)(1-k(1-\delta)/d)$ on $[1-\delta,d/k]$. At $\delta=0$ we get $2\sqrt{1-k/d}=2\sqrt{2/d}\le0.943<1$, so $W^2\le X^{1-\delta''}$ for some $\delta''>0$ when $\delta$ is small. Also $WX^{1-k\eta}\le X^{1/2}$ and $WX^{\eta/d}\le X^{1/2+1/7}$. Summing over $O(\log X)$ dyadic ranges of $P\ge X^{1-\delta}$ and $B_2$ gives~\eqref{eq:prime-tail} with $\eps_1=\delta$ and a power saving.

These cases cover every $d\ge2$ and every $k\ge\max(2,d-2)$: for $d=2$, $k\ge2=d$; for $d=3$, $k=2=d-1$ or $k\ge d$; for $4\le d\le8$, Theorem~\ref{thm:primes}(a); for $d\ge9$, $k\in\{d-2,d-1,d\}$ or $k\ge d+1$.
\end{proof}

\subsection{All degrees}
\begin{proof}[Proof of Corollary~\ref{cor:all-degrees}]
For $d\ge8$, $k_1(d)\le\lceil0.62\,d\rceil$, so the claim is Theorems~\ref{thm:integers} and~\ref{thm:primes}(b). For $2\le d\le7$ we have $\max(2,\lceil0.62\,d\rceil)\ge\max(2,d-2)$, so the claim at primes is Corollary~\ref{cor:primes-all}. At integers, $\max(2,\lceil0.62\,d\rceil)$ equals $d$ for $d=2$, $d-1$ for $3\le d\le5$, and $d-2$ for $d=6,7$; the case $k\ge d$ is due to Ricci~\cite{Ricci}, the case $k=d-1$ to Erd\H{o}s and Hooley~\cite{Erdos53,Hooley67}, and the case $k=d-2$ with $d=6,7$ is~\cite[Thm.~1.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which holds by Hypothesis~H. Larger $k$ are covered by the same results.
\end{proof}

\subsection{Large degrees}
\begin{proof}[Proof of Theorem~\ref{thm:large-degrees}]
In case~(a), Proposition~\ref{prop:table} gives~\eqref{eq:largeprime} for $g$ with the exponent $\lceil\kappa_0d\rceil$; in case~(b), Theorem~\ref{thm:asym-tail} gives it with the exponent $\lceil(4-2\sqrt3+\eps)d\rceil$. In both cases this exponent is at most $k$, and since $p^k\mid g(n)$ implies $p^{k'}\mid g(n)$ for $k'\le k$, the proofs of Theorems~\ref{thm:integers} and~\ref{thm:primes}(b) apply verbatim, with Cited Theorem~\ref{cit:sieve} at integers and Proposition~\ref{prop:sieve-primes} (with $\eps_1=\eps_0$) at primes.
\end{proof}

\section{Simultaneous values at primes}\label{sec:simultaneous}

\begin{proof}[Proof of Theorem~\ref{thm:simultaneous}]
The proof adapts that of~\cite[Cor.~1.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} from integer to prime arguments. The changes are that the main term counts reduced residue classes, and that the tails must be $o(X/\log X)$ and must include all primes $\ell>X^{1-\eps_1}$. For this reason we use Bombieri--Pila for factors of degree $k$ (where the trivial bound of~\OAI{} is not $o(X/\log X)$), the power saving of Theorem~\ref{thm:largeprime} and Proposition~\ref{prop:quartic} below the input scale for factors of degree $k+2\le8$, and Browning's lemma (a power saving, in place of Xiao's estimate) for factors of degree $k+2\ge9$. Let $G$ be the set of distinct primitive irreducible polynomials with positive leading coefficient that occur, up to sign and content, as nonconstant irreducible factors of some $F_i$; shared factors are counted once. Put $D=\sum_{g\in G}\deg g$. Let $\mathcal P_0$ be the finite set of primes dividing the contents and leading coefficients of the $F_i$, the discriminants of the $g\in G$, and the resultants $\operatorname{Res}(g,g')$ for $g\ne g'$ in $G$; these are nonzero because the $g$ are distinct irreducibles.

\emph{Separation of factors.} Let $\ell\notin\mathcal P_0$. If $\ell\mid g(n)$ and $\ell\mid g'(n)$ for $g\ne g'$, then $\ell\mid\operatorname{Res}(g,g')$, since $ug+vg'=\operatorname{Res}(g,g')$ for some $u,v\in\Z[x]$. Hence for each $n$ at most one $g\in G$ has $\ell\mid g(n)$, and, as $\ell$ divides no content, $\ell^k\mid F_i(n)$ for some $i$ if and only if $\ell^k\mid g(n)$ for some $g\in G$. By Hensel's lemma $\rho_g(\ell^k)=\rho_g(\ell)\le\deg g$, so $\#\Omega^*_\ell\le\sum_{g\in G}\rho_g(\ell^k)\le D$ for $\ell\notin\mathcal P_0$. In particular $\cstar_F$ converges absolutely, and $\cstar_F>0$ if and only if $\#\Omega^*_\ell<\varphi(\ell^k)$ for every $\ell$. If $\#\Omega^*_\ell=\varphi(\ell^k)$ for some $\ell$, every prime $p\ne\ell$ fails and the count is at most $1$; assume otherwise. Only finitely many primes $p$ have $F_i(p)=0$ for some $i$.

\emph{Main term.} As in the proof of Proposition~\ref{prop:sieve-primes}, for fixed $Y\ge\max\mathcal P_0$ the number of primes $p\in(X,2X]$ with $\ell^k\nmid F_i(p)$ for all $i$ and all $\ell\le Y$ is $\cstar_{F,Y}(\pi(2X)-\pi(X))+o_Y(X/\log X)$, where $\cstar_{F,Y}=\prod_{\ell\le Y}(1-\#\Omega^*_\ell/\varphi(\ell^k))$; the admissible classes modulo $\prod_{\ell\le Y}\ell^k$ are counted by the Chinese remainder theorem.

\emph{Tail.} The remaining primes satisfy $\ell^k\mid g(p)$ for some $\ell>Y$ and some $g\in G$. Ranges (i) and (ii) of the proof of Proposition~\ref{prop:sieve-primes} apply to each $g$, with $d$ replaced by $D$, and contribute $O(D\,Y^{1-k}X/\log X)+o(X/\log X)$. It remains to show, for each $g\in G$ of degree $d_g\le k+2$ and some fixed $\eps_1>0$, that
\[
 T_g(X):=\#\{n\sim X:\ \ell^k\mid g(n)\text{ for some prime }\ell>X^{1-\eps_1}\}=o(X/\log X).
\]
\begin{itemize}
\item $d_g\le k-1$: for large $X$ and $\eps_1<1/k$, $0<|g(n)|\ll X^{d_g}<X^{k(1-\eps_1)}$ except for at most one root of a linear $g$, so $T_g(X)\le1$. All linear factors (including $x$) are of this kind.
\item $d_g=k$: as in the case $k=d$ of the proof of Corollary~\ref{cor:primes-all}, $T_g(X)\ll X^{1/2+(k+1)\eps_1+\eps}$.
\item $d_g=k+1$: as in the case $k=d-1$ of that proof, $T_g(X)\ll X^{1-\eps'}$ by~\cite{Reuss15}.
\item $d_g=k+2\le8$: by Proposition~\ref{prop:quartic} if $d_g=4$, and by Theorem~\ref{thm:largeprime} with the certificate for $(d_g,d_g-2)$ of Proposition~\ref{prop:computations} and Lemma~\ref{lem:cert-Cstar} if $5\le d_g\le8$, $T_g(X)\ll X^{1-\delta}$ with $\eps_1=\eps_0$.
\item $d_g=k+2\ge9$: as in the case $d\ge9$ of the proof of Corollary~\ref{cor:primes-all}, by Browning's lemma, $T_g(X)\ll X^{1-\delta}$.
\end{itemize}
Taking $\eps_1$ to be the least of the finitely many admissible values and concluding as in the proof of Proposition~\ref{prop:sieve-primes} proves the theorem. The results of~\OAI{} enter only through Proposition~\ref{prop:quartic} and Theorem~\ref{thm:largeprime}, that is, in the fourth case above.
\end{proof}

\begin{remark}
At primes $\ell\in\mathcal P_0$ the local factor of $\cstar_F$ must be computed from the joint set $\Omega^*_\ell$; it need not equal the product of the factors of the individual $F_i$ or of the individual $g$. For instance, for $F=x(x+2)(x^4+1)$ one finds $\#\Omega^*_{17}=20$ for $k=2$ (Section~\ref{sec:numerics}).
\end{remark}
\section{Numerical checks}\label{sec:numerics}

The densities at prime arguments differ from those at integer arguments, and the following computations test the prime-argument densities of Theorems~\ref{thm:primes} and~\ref{thm:simultaneous} with $k=2$. The predicted constant $\cstar_L$ is the Euler product truncated at $L=10^4$. The ``sieve'' column counts primes $p\le2\cdot10^6$ (there are $148{,}933$) with $\ell^2\nmid F(p)$ for all primes $\ell\le10^4$; it tests the main term. The ``exact'' column counts primes $p\le2\cdot10^4$ (there are $2{,}262$) for which $F(p)$ is squarefree, using complete factorization; it tests everything, at small scale. The integer density is given for comparison.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
$F$ & $\cstar_L$ & sieve, $p\le2\cdot10^6$ & exact, $p\le2\cdot10^4$ & integer density\\
\midrule
$p^4+2$ & $0.647256$ & $0.646700$ & $0.645889$ & $0.7567$\\
$p^4+1$ & $0.979881$ & $0.979729$ & $0.977454$ & $0.9808$\\
$p^4+1$ and $p^4+2$ & $0.634234$ & $0.633479$ & $0.630416$ & $0.7422$\\
$(p^2+1)(p^4+2)$ & $0.565681$ & $0.565180$ & $0.564103$ & $0.6771$\\
$p(p+2)(p^4+1)$ & $0.691660$ & $0.691761$ & $0.685676$ & $0.2997$\\
$p^2+1$, $p^3+2$, $p^4+1$ & $0.788636$ & $0.788475$ & $0.782935$ & $0.8197$\\
$p^4+p+2$ & $0.467649$ & $0.467546$ & $0.468612$ & $0.4728$\\
$p^4+3p+6$ & $0.461268$ & $0.460684$ & $0.458444$ & $0.4670$\\
$p^4+p+2$ and $p^4+3p+6$ & $0$ & $0$ & $0$ & $0.2204$\\
\bottomrule
\end{tabular}
\caption{Proportion of primes $p$ with all listed values squarefree.}
\label{tab:numerics}
\end{table}

All observed proportions lie within one standard deviation of $\cstar_L$; the truncation error of the product is at most $\sum_{\ell>10^4}D/(\ell(\ell-1))<10^{-4}$. For $p(p+2)(p^4+1)$ the joint local factor $1-20/272$ at $\ell=17$ is essential: the product of the factors of the individual polynomials gives $0.732830$. For $p^4+2$ alone the local factor at $3$ is $1-2/6$ at prime arguments but $1-2/9$ at integer arguments; the exact count differs from the integer-argument prediction by many standard deviations. The last row is the joint obstruction at $\ell=2$ described after Theorem~\ref{thm:simultaneous}: for odd $p$, one of the two values is divisible by $4$, although each value alone has positive density, as the two preceding rows show. The scripts are in the ancillary files.
\section{Remarks on the range of the method}\label{sec:remarks}

\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{What stops the certificate.} For each $d$ with $9\le d\le58$, the certificate (with $K_0=3000$, $\tau=1/50000$ and Rule~P) fails at $k_0(d)-1$, and the first failing cell is the first cell $[1,3001/3000]$, on the gap condition~\ref{C:gap}; for $d=8$, the exponent $k=4$ violates the side condition $k\ge d/(2(1-\eps_0))$ of Theorem~\ref{thm:largeprime}, and the certificate fails as well, in $1310$ of the $2124$ regular cells, on the gap condition, starting at the first cell. When the shift is handled instead through a window $[3/20,R]$ of ratios as in~\cite[(10.5)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, with $R\ge5$ as large as the endpoint inequalities allow, then for $d=29$ and $31\le d\le58$ the least exponent certified is larger, and one step below it the certificate fails only on the ratio window, which Lemma~\ref{lem:tangent} removes. The side condition cannot be weakened much in this setup: for $k<d/2$ the function $\phi_d$ is not monotone on $[1,d/k]$, and Lemma~\ref{lem:coverage} fails.
\item \emph{Smaller degrees.} With $k=d-3$ nothing is gained for $d\le7$: for $d=5,6$ this exponent violates the side condition of Theorem~\ref{thm:largeprime} (for $d=6$ only through $\eps_0$, and there the certificate also fails, in $1221$ of the $2125$ cells with Rule~Q), and for $d=7$ the certificate fails on the gap condition~\ref{C:gap} in more than $450$ of the $1347$ cells, with either rule. The method as it stands therefore gives nothing below $d-2$ for $d\le7$.
\item \emph{Quartics.} For $d=4$ our general certificate (without the quartic mode of~\OAI) reaches only $k=3$. The exponent $k=2$ requires the additional quartic geometry of~\cite[\S\S6.3, 8]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which is used in Proposition~\ref{prop:quartic}.
\item \emph{Binomials.} For $f=x^d+c$ Heath-Brown~\cite{HB13} has the range $k\ge(5d+3)/9$, at integers and at primes. Its least integer exponent equals $k_0(d)$ for $d\in\{8,9,11,13,14,16,18,20\}$, for $d\in\{23,25,27,29\}$, for $31\le d\le40$ and for $d\in\{42,44,46,48\}$; it is smaller for $d\in\{10,12,15,17,19,21,22\}$ and $d\in\{24,26,28,30\}$; and it exceeds $k_0(d)$ by one for $d\in\{41,43,45,47\}$ and $49\le d\le58$. For $59\le d\le4799$ it is at most the exponent given by Theorems~\ref{thm:integers} and~\ref{thm:large-degrees}(a), and for $d\ge4800$ it exceeds $\lceil0.55\,d\rceil$, an exponent of Theorem~\ref{thm:large-degrees}(a) (as $0.55<5/9$).
\item \emph{Explicit constants.} The error terms are not explicit. The certificates use only strict inequalities, so the savings are fixed positive constants. However, the implied constants of~\OAI{} are not made explicit there, and the lower-order terms in the Hilbert functions of Cited Theorems~\ref{cit:bicone} and~\ref{cit:hilbert} are large and negative for moderate parameters, so no explicit range of $X$ follows without further work.
\item \emph{Dependence on~\OAI.} The results of this paper that go beyond earlier work depend on~\OAI{} only through Hypothesis~H. Theorems~\ref{thm:H2} and~\ref{thm:H3} use the arguments of~\OAI, not only its statements; so a gap in one of those arguments could affect Theorem~\ref{thm:H2} or~\ref{thm:H3} even if the corresponding statement of~\OAI{} held.
\item \emph{Formal verification.} The finite certificates of Proposition~\ref{prop:computations} are checked by computer (Section~\ref{sec:computations}), the finite checks in the proofs of Propositions~\ref{prop:tail} and~\ref{prop:table} are done in rigorous interval arithmetic by the two programs described in Section~\ref{sec:tail}, and the finite conditions of the enlarged quartic cell in the proof of Theorem~\ref{thm:H3} are checked in exact arithmetic; but none of these, nor the proofs of Appendix~\ref{app:H2}, nor the arguments of~\OAI, is checked in a proof assistant.
\end{enumerate}
\appendix
\section{The table and the ancillary files}\label{app:data}

Table~\ref{tab:full} lists, for $8\le d\le58$: Browning's exponent $\lceil(3d+1)/4\rceil$; $k_0(d)$; the number of cells $z_d-K_0$ and the stopping index $z_d$ ($K_0=3000$); the least value over all cells, including the enlarged first cell, of $\mathrm{gap}$ minus the right-hand side of~\ref{C:gap}; and the largest value of $\widehat S/d$. The exact rational values are in the ancillary file \texttt{table\_k0.csv}; the decimals below are rounded. The certificates of Proposition~\ref{prop:computations}(c), for $59\le d\le400$, are summarized in \texttt{table\_062.csv}.

{\small
\begin{longtable}{@{}rrrrrrrr@{}}
\caption{The certificates for $8\le d\le58$.}\label{tab:full}\\
\toprule
$d$ & Browning & $k_0(d)$ & $k_0/d$ & cells & $z_d$ & least margin & max $\widehat S/d$\\
\midrule
\endfirsthead
\toprule
$d$ & Browning & $k_0(d)$ & $k_0/d$ & cells & $z_d$ & least margin & max $\widehat S/d$\\
\midrule
\endhead
8 & 7 & \textbf{5} & 0.625 & 873 & 3873 & 0.02373 & 0.451\\
9 & 7 & \textbf{6} & 0.667 & 552 & 3552 & 0.11172 & 0.369\\
10 & 8 & \textbf{7} & 0.700 & 320 & 3320 & 0.18888 & 0.314\\
11 & 9 & \textbf{7} & 0.636 & 782 & 3782 & 0.04714 & 0.405\\
12 & 10 & \textbf{8} & 0.667 & 552 & 3552 & 0.11454 & 0.344\\
13 & 10 & \textbf{8} & 0.615 & 952 & 3952 & 0.00979 & 0.437\\
14 & 11 & \textbf{9} & 0.643 & 731 & 3731 & 0.06847 & 0.376\\
15 & 12 & \textbf{10} & 0.667 & 552 & 3552 & 0.12253 & 0.327\\
16 & 13 & \textbf{10} & 0.625 & 873 & 3873 & 0.03876 & 0.403\\
17 & 13 & \textbf{11} & 0.647 & 698 & 3698 & 0.08697 & 0.355\\
18 & 14 & \textbf{11} & 0.611 & 988 & 3988 & 0.01912 & 0.426\\
19 & 15 & \textbf{12} & 0.632 & 820 & 3820 & 0.06229 & 0.379\\
20 & 16 & \textbf{12} & 0.600 & 1084 & 4084 & 0.00580 & 0.444\\
21 & 16 & \textbf{13} & 0.619 & 922 & 3922 & 0.04472 & 0.399\\
22 & 17 & \textbf{14} & 0.636 & 782 & 3782 & 0.08173 & 0.360\\
23 & 18 & \textbf{14} & 0.609 & 1009 & 4009 & 0.03206 & 0.416\\
24 & 19 & \textbf{15} & 0.625 & 873 & 3873 & 0.06597 & 0.378\\
25 & 19 & \textbf{15} & 0.600 & 1084 & 4084 & 0.02287 & 0.431\\
26 & 20 & \textbf{16} & 0.615 & 952 & 3952 & 0.05400 & 0.394\\
27 & 21 & \textbf{16} & 0.593 & 1150 & 4150 & 0.01620 & 0.443\\
28 & 22 & \textbf{17} & 0.607 & 1022 & 4022 & 0.04498 & 0.408\\
29 & 22 & \textbf{17} & 0.586 & 1208 & 4208 & 0.01143 & 0.454\\
30 & 23 & \textbf{18} & 0.600 & 1084 & 4084 & 0.03793 & 0.420\\
31 & 24 & \textbf{18} & 0.581 & 1259 & 4259 & 0.00796 & 0.463\\
32 & 25 & \textbf{19} & 0.594 & 1139 & 4139 & 0.03244 & 0.431\\
33 & 25 & \textbf{19} & 0.576 & 1305 & 4305 & 0.00548 & 0.471\\
34 & 26 & \textbf{20} & 0.588 & 1189 & 4189 & 0.02857 & 0.440\\
35 & 27 & \textbf{20} & 0.571 & 1346 & 4346 & 0.00362 & 0.478\\
36 & 28 & \textbf{21} & 0.583 & 1234 & 4234 & 0.02535 & 0.448\\
37 & 28 & \textbf{21} & 0.568 & 1384 & 4384 & 0.00268 & 0.484\\
38 & 29 & \textbf{22} & 0.579 & 1275 & 4275 & 0.02306 & 0.455\\
39 & 30 & \textbf{22} & 0.564 & 1417 & 4417 & 0.00199 & 0.489\\
40 & 31 & \textbf{23} & 0.575 & 1312 & 4312 & 0.02138 & 0.461\\
41 & 31 & \textbf{23} & 0.561 & 1448 & 4448 & 0.00147 & 0.494\\
42 & 32 & \textbf{24} & 0.571 & 1346 & 4346 & 0.02002 & 0.467\\
43 & 33 & \textbf{24} & 0.558 & 1477 & 4477 & 0.00106 & 0.497\\
44 & 34 & \textbf{25} & 0.568 & 1378 & 4378 & 0.01887 & 0.472\\
45 & 34 & \textbf{25} & 0.556 & 1503 & 4503 & 0.00090 & 0.501\\
46 & 35 & \textbf{26} & 0.565 & 1407 & 4407 & 0.01827 & 0.476\\
47 & 36 & \textbf{26} & 0.553 & 1527 & 4527 & 0.00100 & 0.504\\
48 & 37 & \textbf{27} & 0.563 & 1433 & 4433 & 0.01790 & 0.480\\
49 & 37 & \textbf{27} & 0.551 & 1549 & 4549 & 0.00132 & 0.507\\
50 & 38 & \textbf{28} & 0.560 & 1458 & 4458 & 0.01764 & 0.483\\
51 & 39 & \textbf{28} & 0.549 & 1570 & 4570 & 0.00165 & 0.509\\
52 & 40 & \textbf{29} & 0.558 & 1481 & 4481 & 0.01745 & 0.487\\
53 & 40 & \textbf{29} & 0.547 & 1589 & 4589 & 0.00200 & 0.511\\
54 & 41 & \textbf{30} & 0.556 & 1503 & 4503 & 0.01728 & 0.490\\
55 & 42 & \textbf{30} & 0.545 & 1607 & 4607 & 0.00238 & 0.513\\
56 & 43 & \textbf{31} & 0.554 & 1523 & 4523 & 0.01719 & 0.493\\
57 & 43 & \textbf{31} & 0.544 & 1624 & 4624 & 0.00278 & 0.515\\
58 & 44 & \textbf{32} & 0.552 & 1542 & 4542 & 0.01715 & 0.495\\
\bottomrule
\end{longtable}
}

\subsection*{Ancillary files}
The ancillary archive contains the programs of Section~\ref{sec:computations} (the implementation with Rule~P, the implementation with Rule~Q, and the separate verifier), the per-cell certificates for all cases of Proposition~\ref{prop:computations}, the tables, the two programs for the finite checks in the proofs of Propositions~\ref{prop:tail} and~\ref{prop:table}, with the logs of those checks, a script that recomputes the table of~$k_0(d)$ and the comparisons and extremal values derived from the certificates, the script behind Table~\ref{tab:numerics}, the computer-algebra checks of Remark~\ref{rem:checks}, and the programs and tables for the certificate with a widened window $[3/20,R]$, $R\ge5$, in place of the window of~\cite[(10.5)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, including the reproduction of Table~1 of~\OAI. It also contains, in its folder \texttt{h2}, the complete write-ups of the proofs of Theorems~\ref{thm:H2} and~\ref{thm:H3} (see the start of Appendix~\ref{app:H2}), and a program that checks the finite conditions of the enlarged quartic cell. Its file \texttt{README.md} lists the files and gives the requirements and the commands for every check, and the running times of the main ones.
\section{\texorpdfstring{Proofs of Theorems~\ref{thm:H2} and~\ref{thm:H3}}{Proofs of the extension theorems}}\label{app:H2}

Hypothesis~H covers the arguments of~\OAI{} only in their own setting, that is, under the standing assumptions of~\OAI: $k=d-2$ and $p>X$ in~\cite[\S\S4--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, $4\le d\le8$ in~\cite[\S\S10--11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and $f=x^4+1$ in~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. We read the parts of~\OAI{} that we use line by line for every occurrence of $k$ and $p$, and of properties of $x^4+1$. Apart from the steps re-proved below, each step involves neither $k$ nor $p$, or involves $k$ only symbolically, as an exponent, a degree or a weight, with reasoning unchanged for every $k\ge1$. That such a step remains valid for every $k$, and for $p^k>X$, does not follow from Hypothesis~H alone: it follows from this check, which shows that the step uses neither $k=d-2$ nor $p>X$ (nor $f=x^4+1$); we then cite the step by its place in~\OAI. The uses of $p>X$ include the indirect ones through the multiplicity conclusion of~\cite[Lemma~4.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, in~\cite[Prop.~9.2 and \S11.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and, for quartics, \cite[Lemma~6.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; the last sentence of Cited Theorem~\ref{cit:balanced} covers them (\S\ref{app:H2-curves} and the proof of Theorem~\ref{thm:largeprime}), and for quartics Lemma~\ref{lem:H2-band} does. No step cited for $d\ge5$ uses $4\le d\le8$, and for $d\ge5$ the assumption $k=d-2$ enters the proofs of the Cited Theorems only in the construction of the weights of Cited Theorem~\ref{cit:surface}, through the bound ``$b+\eta\le3$'' at the end of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} (\S\ref{app:H2-surface}). Constants may depend on $f$ and $k$, but not on $P$. The complete write-ups are the ancillary notes in the folder \texttt{h2} of the ancillary archive, which record the check above part by part (as lists of the occurrences of $k$ and $p$, and for~\cite[\S4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} as comparisons with its proofs): \texttt{H2\_ITEMS.md} for~\S\S\ref{app:H2-balanced}--\ref{app:H2-paired}, \texttt{ITEM\_3\_4.md} for~\S\S\ref{app:H2-bicone}--\ref{app:H2-cuts}, \texttt{ITEM\_5.md} to \texttt{ITEM\_8.md} for~\S\S\ref{app:H2-lattice}--\ref{app:H2-surface}, and \texttt{ITEM\_H3.md} for~\S\ref{app:H2-H3}.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:balanced}}{Balanced factorization}}\label{app:H2-balanced}
This is~\cite[Lemma~4.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Its argument is the same for every $k$, and it uses $p>X$ twice: to exclude finitely many bad primes, and, through $p^k>X$, in the multiplicity statement. We give the proof with these two points changed; it uses only standard facts. Let $c>0$ be the leading coefficient of $f$, let $F(T)=c^{d-1}f(T/c)$, the monic minimal polynomial of $c\theta$, and let $S_0$ be the set of primes dividing $c\operatorname{disc}(F)\,[\mathcal O_K:\Z[c\theta]]$. Since $p^k>X$, we have $p>X^{1/k}$, so $p\notin S_0$ once $X>(\max S_0)^k$, which replaces the condition $p>X$ here. For $p\notin S_0$ the order $\Z[c\theta]$ is maximal at $p$ and $F$ is separable modulo $p$; as $p\mid F(cn)=c^{d-1}f(n)=N_{K/\Q}(cn-c\theta)$, Dedekind--Kummer gives a prime $\mathfrak p$ of degree one above $p$ that is the only prime above $p$ containing $cn-c\theta$, so $v_{\mathfrak p}(cn-c\theta)=v_p(f(n))\ge k$. Let $\mathfrak c$ be the one among fixed integral representatives of the ideal classes for which $\mathfrak p\mathfrak c=(\alpha)$ is principal; then $|N(\alpha)|=pN(\mathfrak c)$, and after multiplying $\alpha$ by a unit, $|\sigma_i(\alpha)|\asymp|N(\alpha)|^{1/d}\asymp P^{1/d}$ by Dirichlet's unit theorem. With $q=\prod_{\mathfrak c}N(\mathfrak c)^k$ and $\mu=cq$, the element $\beta=\mu(n-\theta)/\alpha^k$ generates $[(cn-c\theta)\mathfrak p^{-k}]\,[q\mathfrak c^{-k}]$, a product of integral ideals (as $N(\mathfrak c)\in\mathfrak c$), and $|\sigma_i(\beta)/\mu|=|n-\theta_i|/|\sigma_i(\alpha)|^k\asymp X/P^{k/d}$. For the last sentence, fix $\mathfrak c$ and $\alpha$; then $p=|N(\alpha)|/N(\mathfrak c)$ is fixed. As $\operatorname{disc}F=c^{(d-1)(d-2)}\operatorname{disc}f$ and $p\notin S_0$, $f$ has degree $d$ and is separable modulo $p$, so the $n$ with $p^k\mid f(n)$ lie in at most $d$ classes modulo $p^k$ (Hensel), and since $p^k>X$ each class meets $(X,2X]$ in at most one integer.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:paired}}{Paired boxes}}\label{app:H2-paired}
This is~\cite[Lemma~4.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Its proof uses neither $k=d-2$ nor $p>X$, only the conclusions of Cited Theorem~\ref{cit:balanced}, $0<w<1$ and $M\asymp X^w$; $k$ enters through $\kappa=x_0^ky_0/n$ and the $k^d$ choices of $k$-th roots. With $x_0,y_0$ coordinates of largest modulus, Cited Theorem~\ref{cit:balanced} gives $|a_i(1,s)|,|b_i(1,t)|\asymp1$ and $|\kappa|\asymp1$, as $|x_0|^k|y_0|\asymp|\sigma_i(\alpha)|^k|\sigma_i(\beta)|\asymp X$. The forward map comes from $(1-\theta_iz)/a_i(1,s)^k=\kappa\,b_i(1,t)$. Conversely $(1-\theta_iz)/b_i(1,t)=\kappa\,a_i(1,s)^k$ lies in a fixed annulus, and the choices of roots compatible with a counted point are $\gamma\,a_i(1,s)$ with one $\gamma$, $\gamma^k=\kappa$, $|\gamma|\asymp1$, from which $s$ is recovered linearly. As $w<1$, the $z$-range has length $O(M^{-1})$, so the forward map, and each of the at most $k^d$ reverse branches continued to the common grid base of a $t$-box (the form used in~\cite[\S5.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}), move a box to a set of diameter $O(M^{-1})$; this gives $O(k^d)$ partners and $O(M^{d-1})$ pairs.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:bicone}}{The bicone}}\label{app:H2-bicone}
This is~\cite[Lemma~5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, proved in~\cite[\S5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. That proof, which relies on the Cohen--Macaulay criterion of~\cite[\S5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} (containing no $k$), holds for every $k\ge1$, because $k$ plays no role in it except through the bidegree $(k,1)$ of the monomials $a_i^kb_i$ (Proof~A in \texttt{ITEM\_3\_4.md}). We give instead the proof by the fine grading of Remark~\ref{rem:checks}; it cites nothing and gives the polynomial form of the Hilbert function used in~\S\ref{app:H2-cuts}.

Put $\pi_i=a_i^kb_i$ and $W=\operatorname{span}_\C\{(1)_i,(\theta_i)_i\}$, let $\mu_1,\dots,\mu_{d-2}$ be a basis of the linear forms on $\C^d$ vanishing on $W$, and let $I=(\Lambda_1,\dots,\Lambda_{d-2})\subset\C[a,b]$ with $\Lambda_m=\sum_i\mu_{m,i}\pi_i$; this is the defining ideal of $\mathcal B$. Put $L_0=(\pi_1-\pi_2)/(\theta_2-\theta_1)$ and $N_0=(\theta_2\pi_1-\theta_1\pi_2)/(\theta_2-\theta_1)$, of bidegree $(k,1)$, let $\mathcal T=\{a_1\cdots a_d\ne0\}$, and let $N_d(n)=\binom{n+d-1}{d-1}$ for $n\ge0$ and $N_d(n)=0$ for $n<0$.

\begin{lemma}\label{lem:H2-bicone}
Let $d\ge2$ and $k\ge1$, and let $\theta_1,\dots,\theta_d\in\C$ be distinct.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Lambda_1,\dots,\Lambda_{d-2}$ is a regular sequence in $\C[a,b]$.
\item Each $a_i$ is a nonzerodivisor on $\C[a,b]/I$, and $I$ is prime. The map $N\mapsto N_0$, $L\mapsto L_0$ induces an isomorphism from $\C[a^{\pm1}][N,L]$, where $\C[a^{\pm1}]=\C[a_1^{\pm1},\dots,a_d^{\pm1}]$, onto the localization of $\C[a,b]/I$ at $a_1\cdots a_d$; its inverse maps $b_i$ to $a_i^{-k}(N-\theta_iL)$, so that $\pi_i\equiv N_0-\theta_iL_0\pmod I$.
\item For all $A,B\ge0$, the dimension $h(A,B)$ of $(\C[a,b]/I)_{(A,B)}$ is $\sum_{m=0}^{d-2}(-1)^m\binom{d-2}mN_d(A-km)N_d(B-m)$.
\item For $A\ge\max(0,k(d-2)-d+1)$ and $B\ge0$, $h(A,B)=R(A,B)+P(A,B)$, where $P$ is a polynomial of total degree at most $d-1$ depending only on $d$ and $k$.
\item $\dim\mathcal B=d+2$, $\dim\mathcal V=d$, and $I$ is the ideal of the bihomogeneous forms vanishing on $\mathcal V$.
\end{enumerate}
\end{lemma}

\begin{proof}
Grade $\C[a,b]$ by $\Z^d\times\Z$, with $\deg a_i=(\epsilon_i,0)$ and $\deg b_i=(-k\epsilon_i,1)$, $\epsilon_i$ the unit vectors. Then $a^\alpha b^\beta$ has degree $(\alpha-k\beta,|\beta|)$, a part of degree $(\gamma,B)$ has bidegree $(|\gamma|+kB,B)$, and each $\pi_i$ has degree $(0,1)$, so $I$ is homogeneous. Fix $\gamma\in\Z^d$, put $m(\gamma)_i=\max(0,\lceil-\gamma_i/k\rceil)$ and $\phi_\gamma=a^{\gamma+km(\gamma)}b^{m(\gamma)}$. The monomials of degree $(\gamma,\cdot)$ are the $a^{\gamma+k\beta}b^\beta$ with $\beta\ge0$ and $\gamma+k\beta\ge0$, that is, with $\beta\ge m(\gamma)$; writing $\beta=m(\gamma)+\beta'$, they are the distinct monomials $\phi_\gamma\pi^{\beta'}$. With the injective map $\iota\colon\C[T_1,\dots,T_d]\to\C[a,b]$, $T_i\mapsto\pi_i$, and $J=(\mu_1(T),\dots,\mu_{d-2}(T))$, this gives
\[
 \C[a,b]=\bigoplus_{\gamma\in\Z^d}\phi_\gamma\,\iota(\C[T]),\qquad I=\bigoplus_{\gamma\in\Z^d}\phi_\gamma\,\iota(J).
\]
The map $\C[T]\to\C[N,L]$, $T_i\mapsto N-\theta_iL$, is surjective with kernel $J$: choose linear forms $Q_1,Q_2$ mapping to $N,L$; then $Q_1,Q_2,\mu_1,\dots,\mu_{d-2}$ is a basis of the linear forms, and the map is $Q_1\mapsto N$, $Q_2\mapsto L$, $\mu_m\mapsto0$. Hence $\C[a,b]/I\cong\bigoplus_\gamma\phi_\gamma\,\C[N,L]$, with $(\C[a,b]/I)_{(\gamma,B)}\cong\C[N,L]_{B-|m(\gamma)|}$.

(i) In the same way $\C[a,b]/(\Lambda_1,\dots,\Lambda_{j-1})\cong\bigoplus_\gamma\phi_\gamma\,\C[T]/(\mu_1,\dots,\mu_{j-1})$, and on each summand $\Lambda_j$ acts as multiplication by $\mu_j$, a nonzero linear form in a polynomial ring.

(ii) Multiplication by $a_i$ maps the $\gamma$-summand to the $(\gamma+\epsilon_i)$-summand, and $m(\gamma+\epsilon_i)$ is $m(\gamma)$ or $m(\gamma)-\epsilon_i$. In the first case $a_i\phi_\gamma=\phi_{\gamma+\epsilon_i}$, and $a_i$ acts as the identity of $\C[N,L]_{B-|m(\gamma)|}$; in the second $a_i\phi_\gamma=\phi_{\gamma+\epsilon_i}\pi_i$, and $a_i$ acts as multiplication by $N-\theta_iL$. Both are injective. So $\C[a,b]/I$ embeds in its localization at $a_1\cdots a_d$, which is $\C[a^{\pm1}][T]/J\cong\C[a^{\pm1}][N,L]$ via $b_i=a_i^{-k}T_i$, a domain; hence $I$ is prime. Under this isomorphism $N_0$ and $L_0$ map to $N$ and $L$.

(iii) By (i), each $\Lambda_m$ multiplies the bigraded Hilbert series by $1-z_1^kz_2$, so the Hilbert series of $\C[a,b]/I$ is $(1-z_1^kz_2)^{d-2}(1-z_1)^{-d}(1-z_2)^{-d}$, and (iii) follows from $(1-z)^{-d}=\sum_{n\ge0}N_d(n)z^n$.

(iv) Put $P_d(x)=(x+1)\cdots(x+d-1)/(d-1)!$, so that $N_d(n)=P_d(n)$ for $n\ge-(d-1)$. In the stated range $A-km\ge-(d-1)$ and $B-m\ge-(d-1)$ for $0\le m\le d-2$, so $h=\Delta^{d-2}\psi$ with $\psi(A,B)=P_d(A)P_d(B)$ and $\Delta F(A,B)=F(A,B)-F(A-k,B-1)$. On polynomials $\Delta=1-e^{-D_k}=D_k(1-D_k/2+\cdots)$ with $D_k=k\partial_A+\partial_B$, so on this range $h$ agrees with the polynomial $\Delta^{d-2}\psi$, of degree at most $d$, whose part of degree $d$ is
\[
 \frac{D_k^{d-2}(A^{d-1}B^{d-1})}{((d-1)!)^2}=\sum_{j=1}^{d-1}\binom{d-2}{j-1}k^{j-1}\frac{A^{d-j}B^j}{(d-j)!\,j!}=R(A,B).
\]

(v) By (ii), $\mathcal B\cap\mathcal T\cong(\C^*)^d\times\C^2$ is dense in the irreducible $\mathcal B$, so $\dim\mathcal B=d+2$. The torus $(\C^*)^2$ acts freely, with quotient $\mathcal V$, on the complement in $\mathcal B$ of the sets where the vector $a$ or the vector $b$ is zero, so $\dim\mathcal V=d$; a bihomogeneous form vanishing on $\mathcal V$ vanishes on this dense open subset of $\mathcal B$, hence lies in $\sqrt I=I$.
\end{proof}

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:cuts}}{Archimedean cuts}}\label{app:H2-cuts}
This is~\cite[Prop.~5.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, proved in~\cite[\S\S5.2--5.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. These sections do not mention $p$, which enters only through Cited Theorems~\ref{cit:balanced} and~\ref{cit:paired}, and do not use $k=d-2$. The following steps contain no $k$ and need no change: the uniform Taylor determinant estimate~\cite[\S5.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the integer lower bound~\cite[(5.5)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the count of monomials in the small variables~\cite[\S5.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the rank bound on a hypersurface, uniform in its coefficients~\cite[\S5.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and the Cohen--Macaulay criterion~\cite[\S5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. We write out the steps involving $k$, in the notation of Lemma~\ref{lem:H2-bicone}.

\emph{First cut.} For $B_1=t_*A_1$, Lemma~\ref{lem:H2-bicone}(iv) gives $\dim(\C[a,b]/I)_{(A_1,B_1)}=H(t_*)A_1^d/d!+O(A_1^{d-1})$; with the first inequality of~\eqref{eq:cut-conditions} and the estimates above, for a fixed large $A_1$ and large $X$ there is $G\in\C[a,b]_{(A_1,B_1)}\setminus I$ vanishing at the points of the box. By Lemma~\ref{lem:H2-bicone}(ii), $\tilde G=(a_1\cdots a_d)^{kB_1}G(a,((N-\theta_iL)a_i^{-k})_i)$ is a nonzero polynomial, of degree $A_1+k(d-1)B_1$ in $a$ and $B_1$ in $(N,L)$, and $\tilde G(a,n,1)=0$ at the points, where $(N_0,L_0)=(n,1)$ and all $a_i\ne0$. Its irreducible factors are bihomogeneous; those associate to some $a_i$ or to $L$ do not vanish at the points and are discarded.

\emph{Saturation.} Let $F=\sum_{|\alpha|=l}a^\alpha f_\alpha(N,L)$, with multi-indices $\alpha$, be a remaining factor, of bidegree $(l,s_0)$. Write $f_\alpha=\prod_i(N-\theta_iL)^{\nu_{i,\alpha}}g_\alpha$ with $g_\alpha(\theta_i,1)\ne0$, put $e_i=\min_\alpha(\alpha_i+k\nu_{i,\alpha})$, and let
\[
 C=\sum_\alpha a^{\alpha+k\nu_\alpha-e}\,b^{\nu_\alpha}\,g_\alpha(N_0,L_0)
\]
as in~\cite[(5.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; all exponents are nonnegative. As $a^{k\nu_\alpha}b^{\nu_\alpha}=\prod_i\pi_i^{\nu_{i,\alpha}}\equiv\prod_i(N_0-\theta_iL_0)^{\nu_{i,\alpha}}$ modulo $I$, we have $a^eC\equiv F(a,N_0,L_0)$, so $C\notin I$ and $C$ vanishes at the points where $F$ does. The $\alpha$-term has $a$-degree $|\alpha|+k|\nu_\alpha|-|e|+k\deg g_\alpha$ and $b$-degree $|\nu_\alpha|+\deg g_\alpha=s_0$, so $C$ is bihomogeneous of bidegree $(\lambda,s_0)$ with $\lambda=l+ks_0-\sum_ie_i$.

\emph{Boundary.} On $\mathcal B$, $(\pi_i)_i=N_0(1)_i-L_0(\theta_i)_i$. Hence $\mathcal B\setminus\mathcal T$ lies in the union of coordinate $d$-planes contained in $\{\pi=0\}$ and of the sets $\Sigma_i=\mathcal B\cap\{a_i=0,\ \pi\ne0\}$; on $\Sigma_i$ we have $N_0=\theta_iL_0$, $L_0\ne0$ and $b_j=(\theta_i-\theta_j)L_0a_j^{-k}$ for $j\ne i$, so $\Sigma_i$ is irreducible of dimension $d+1$, with coordinates $(a_j)_{j\ne i}\in(\C^*)^{d-1}$, $L_0\in\C^*$, $b_i\in\C$. On $\Sigma_i$ the $\alpha$-term of $C$ vanishes unless $\alpha_i+k\nu_{i,\alpha}=e_i$, which holds for some $\alpha$ as $e_i$ is a minimum, and then equals $\kappa_\alpha L_0^{s_0-\nu_{i,\alpha}}\,b_i^{\nu_{i,\alpha}}\prod_{j\ne i}a_j^{\alpha_j-e_j}$ with $\kappa_\alpha=g_\alpha(\theta_i,1)\prod_{j\ne i}(\theta_i-\theta_j)^{\nu_{j,\alpha}}\ne0$. These Laurent monomials are distinct: the exponents determine $\alpha_j$ for $j\ne i$ and $\nu_{i,\alpha}$, and then $\alpha_i=e_i-k\nu_{i,\alpha}$. So $C$ does not vanish on $\Sigma_i$, and $\dim(V(I+(C))\setminus\mathcal T)\le d$.

\emph{Components.} As $I$ is prime and $C\notin I$, the sequence $\Lambda_1,\dots,\Lambda_{d-2},C$ is regular, so by the Cohen--Macaulay criterion every associated prime of $J'=I+(C)$ has dimension $d+1$, and by the boundary bound none contains $a_1\cdots a_d$; thus $\C[a,b]/J'$ embeds in its localization $\C[a^{\pm1},N,L]/(F)$, a domain, and $J'$ is prime. Here $(\lambda,s_0)\ne(0,0)$, as $F$ has zeros on $\mathcal B\cap\mathcal T$. If $\lambda,s_0\ge1$, $V(J')$ is a mixed set. Otherwise $C$ is a form in $a$ alone or in $b$ alone, and~\cite[\S5.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} makes a second cut. Its count of monomials is~\cite[(5.7)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}: by Lemma~\ref{lem:H2-bicone}(iv), applied at $(A,B)$ and at $(A-\lambda,B-s_0)$, for $A\ge\lambda+k(d-2)-d+1$ and $B\ge s_0$,
\[
 \dim(\C[a,b]/J')_{(A,B)}=h(A,B)-h(A-\lambda,B-s_0)=(\lambda\partial_A+s_0\partial_B)R(A,B)+O(A^{d-2}),
\]
which needs the polynomial form of $h-R$, an error $O(A^{d-1})$ being of the order of the main term. The main term is $c_0H_a(t_*)A^{d-1}/(d-1)!$ or $c_0H_b(t_*)A^{d-1}/(d-1)!$, with $c_0$ the degree of $C$, and $c_0$ cancels against the rank bound; so the second inequality of~\eqref{eq:cut-conditions} gives a form $G_2\notin J'$ vanishing at the points, and the components of $V(J'+(G_2))$ have dimension at most $d$; in the pure $b$ case the points of a $t$-box are first split by the at most $k^d$ reverse branches at its grid base (\S\ref{app:H2-paired}).

\emph{Affine sets.} The affine variety $\mathcal A=\{a_i^kb_i=n-\theta_i\}$ is $\mathcal B\cap\{L_0=1\}$, with $n=N_0$. For a closed cone $Z\subseteq\mathcal B$, $((a,b),c)\mapsto(a,cb)$ is an isomorphism $(Z\cap\mathcal A)\times\C^*\to Z\cap\{L_0\ne0\}$; so $\dim(Z\cap\mathcal A)\le\dim Z-1$, with equality and irreducibility for mixed $Z$, where $L_0\notin J'$ because $L\nmid F$. So the affine dimensions are $d$ for the mixed sets and at most $d-1$ for the others. By Bézout, $\deg(Z\cap\mathcal A)\le(k+1)\deg Z$. The numbers and degrees of the sets are bounded in terms of $d,k,t_*,w$ and the margins in~\eqref{eq:cut-conditions}, independently of $\eta$, the box and $X$. For mixed $Z$, in the coordinates $(a,n)$ of $\mathcal A\cap\mathcal T$, where $b_i=(n-\theta_i)a_i^{-k}$, the set $Z\cap\mathcal A\cap\mathcal T=\{F(a,n,1)=0\}$ is dense in $Z\cap\mathcal A$; $F(a,n,1)$ is irreducible, as a factorization would rehomogenize to one of $F$~\cite[\S5.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and of degree $s_0$ in $n$, as $L\nmid F$; and $n$ is constant on $Z\cap\mathcal A$ only if $F$ is a scalar multiple of $N-cL$, when $Z\cap\mathcal A=\{n=c\}$ contains at most one selected point.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:lattice}}{Lattice boxes}}\label{app:H2-lattice}
This is~\cite[Prop.~6.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} with~\cite[Lemma~6.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, proved in~\cite[\S\S6.1--6.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which contain neither $k$ nor $p$ and use the exponents only through the upper bounds $\eta_+,b_+$. The exponent enters only through the inputs: the bounds $|x_i|\ll X^{\eta_+/d}$ and $|y_i|\ll X^{b_+/d}$, which Cited Theorem~\ref{cit:balanced} gives when $\eta\le\eta_+$ and $b=d-k\eta\le b_+$, with constants depending on $f$ and $k$; and the partner bound of Cited Theorem~\ref{cit:paired}, whose constant involves the $k^d$ branches. Both hold in our setting, so the proof carries over; the ancillary note \texttt{ITEM\_5.md} writes it out with explicit constants. The common excess, which defines the ranges $j$, is part of the proof of~\cite[Prop.~6.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; the remark at the start of~\cite[\S6]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} that it is tailored to the Hilbert bounds refers to the shift estimate~\cite[(10.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which is not part of~\cite[Prop.~6.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and which Lemma~\ref{lem:tangent} replaces.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:hilbert}}{Weighted Hilbert bounds}}\label{app:H2-hilbert}
This is~\cite[Prop.~7.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} with~\cite[\S7.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Section~7 of~\OAI{} does not mention $p$ and does not use $k=d-2$; its weights $U,V$ are positive rationals, and $k$ enters only in the following steps, each valid for every integer $k\ge1$. (a) On $Y\cap\mathcal T$, $b_i=(n-\theta_i)a_i^{-k}$, so $Y_{\rm pair}$ has the function field of the hypersurface $F_1=0$, the closure of the image of $Y$ under $(a_1,\dots,a_h,n)$, and $\dim Y_{\rm pair}=h$. Put $n_1=a_1^kb_1+\theta_1$ and write $f_I=\prod_{i\le h}(n-\theta_i)^{\nu_{i,I}}g_I$. The polynomial $C_1=\sum_Ia^{I+k\nu_I-e}b^{\nu_I}g_I(n_1)$ extracted in~\cite[\S7.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} satisfies $a^eC_1\equiv F_1(a,n_1)$ modulo the relations $a_i^kb_i+\theta_i=n_1$ ($2\le i\le h$), because $a^{k\nu_I}b^{\nu_I}=\prod_i(a_i^kb_i)^{\nu_{i,I}}$; so the ideal $\mathfrak a$ generated by these relations and $C_1$ vanishes on $Y_{\rm pair}$, and where $a_1\cdots a_h\ne0$ the quotient by $\mathfrak a$ is $\C[a^{\pm1},n]/(F_1)$, a domain of dimension $h$. (b) Where $a_i=0$ on these relations, $a_i^kb_i=0$ gives $n_1=\theta_i$ and $b_j=(\theta_i-\theta_j)a_j^{-k}$ for $j\ne i$, and $C_1$ restricts to a sum, with nonzero coefficients, of the Laurent monomials $b_i^{\nu_{i,I}}\prod_{j\ne i}a_j^{I_j-e_j}$ over the $I$ with $I_i+k\nu_{i,I}=e_i$; they are distinct because $I_i=e_i-k\nu_{i,I}$. This is the boundary step of~\S\ref{app:H2-cuts}. (c) The monomials of $g_I(n_1)$ have weights $r(kU+V)$, so $C_1$ has exact weight $D$: under $b_i\mapsto qa_i^{-k}$ its part of weight $D$ becomes $a^{-e}$ times the part of largest weight of $F_1(a,q)$ for the weights $U$ on $a$ and $kU+V$ on $q$. And $C_1$ is not constant, since otherwise (a) would make $F_1$ a constant multiple of $a^e$, which is impossible for an irreducible $F_1$ divisible by no $a_i$; so $D\ge\min(U,V)$. (d) Let $\varrho\ge1$ be an integer with $\varrho U,\varrho V\in\Z$ (here the rationality of $U,V$ is used). Homogenized at weighted infinity, with weights $\varrho U$ on $a$, $\varrho V$ on $b$ and $1$ on a new variable $t$, the relations have degree $Q=k\varrho U+\varrho V$, and $C_1$ has degree $E=\varrho D$, an integer combination of $\varrho U$ and $\varrho V$, as $D$ is the weight of a monomial of $C_1$ by~(c). At $t=0$ all products $a_j^kb_j$ coincide; where all $a_j\ne0$ the form of~(c) does not vanish identically, and where some $a_j=0$ all products vanish ($k\ge1$), which gives coordinate $h$-planes. With (a), (b) and Krull's theorem, the complete intersection is irreducible of dimension $h+1$. Its part where $t\,a_1\cdots a_h\ne0$ is $\C[a^{\pm1},n,t^{\pm1}]/(F_1)$, a domain, so the Cohen--Macaulay criterion of~\cite[\S5.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} shows that it is prime, with $t$ a nonzerodivisor. Hence its dehomogenization $\mathfrak a$ is prime; as $\mathfrak a$ vanishes on $Y_{\rm pair}$ and $V(\mathfrak a)$ and $Y_{\rm pair}$ are irreducible of dimension $h$, $\mathfrak a$ is the ideal of $Y_{\rm pair}$. Since $t$ is a nonzerodivisor, dividing by a power of $t$ identifies the part of degree $\lfloor\varrho T\rfloor$ of the homogeneous quotient with the restrictions to $Y_{\rm pair}$ of the polynomials of weight at most $T$; so $H_{Y_{\rm pair}}(T)$ is the coefficient of $z^{\lfloor\varrho T\rfloor}$ in the Hilbert series $(1-z^Q)^{h-1}(1-z^E)/((1-z)(1-z^{\varrho U})^h(1-z^{\varrho V})^h)$. A root of unity whose order divides $\varrho U$ and $\varrho V$ has order dividing $Q$, as $k\in\Z$, and $E$; so the poles other than $z=1$ have order at most $h$, and the leading coefficient is $Q^{h-1}E\varrho^h/((\varrho U)^h(\varrho V)^h)=(kU+V)^{h-1}D/(U^hV^h)$. (e) As $n=a_1^kb_1+\theta_1$ has degree $k+1$, $\deg F_1\le(k+1)^h\deg Y$, which gives the uniformity. (f) For $h=d$, an irreducible $Y$ of dimension $d$ in a set produced by Cited Theorem~\ref{cit:cuts} is a mixed affine set $Z\cap\mathcal A$, the others having dimension at most $d-1$. As $n$ is nonconstant on $Y$, $F$ is not a scalar multiple of $N-cL$, and $F_1$ is a scalar multiple of $F(a,n,1)$ (\S\ref{app:H2-cuts}). Its coefficient polynomials are the $f_\alpha(n,1)$, and $\operatorname{ord}_{n-\theta_i}f_\alpha(n,1)=\nu_{i,\alpha}$ since $g_\alpha(\theta_i,1)\ne0$. So the $e_i$ are those of~\S\ref{app:H2-cuts}, and, as $|\alpha|=l$ and $\max_\alpha\deg f_\alpha(n,1)=s_0$, $D=lU+(kU+V)s_0-U\sum_ie_i=\lambda U+s_0V\ge U+V$.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:curves}}{Curve alternatives}}\label{app:H2-curves}
This is~\cite[Prop.~9.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} with~\cite[Lemma~9.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. Section~9 of~\OAI{} contains no $p$; $p>X$ enters only through the multiplicity bounds of~\cite[Lemma~4.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, that a fixed $n$ carries at most one point of $S$ and a fixed $x'$ at most $d$ points in a fixed ideal case, which follow from Cited Theorem~\ref{cit:balanced} with $p^k>X$ and persist on subsets of $S$. For $d\ge5$ the term $\mathbf 1_{d=4}$ and~\cite[\S8]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} are not used. Several steps apply directly, since they contain no $k$: the cases where $n$ or $x'$ is constant on $C$; the case of two independent families of monomials, which gives $H_C(T)\ge2T/U-O(1)$; the reduction, when the image $\Gamma$ of $C$ in $x'$-space is a line with $\C(C)=\C(\Gamma)$, to a rational parameter $s$, with $a_i=r_i(s-\tau_i)$ on $C$, $r_i\ne0$, and with the coordinates of $y'$ rational functions of $s$ over $\Q$ of bounded degree; and the case where one of them is not a polynomial, in which~\cite[Lemma~9.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} leaves $\ll X^\eps$ integers $s$, each carrying at most $d$ points. The exponent enters through the polynomial $\frac1d\sum_i(a_i^kb_i+\theta_i)$ of~\cite[(9.1)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which equals $n$ on the arithmetic variety and up to a constant has bidegree $(k,1)$ in $(x',y')$ (the bound $\deg n\le k+1$ is a degree in these coordinates, not along $C$), so that $n$ is a polynomial in $s$ on $C$ when $y'$ is; and through the degree chain in that case. Then $b_i\in\C[s]$, $n$ is nonconstant, and $r_i^k(s-\tau_i)^kb_i(s)=n(s)-\theta_i$. At $s=\tau_i$ this gives $n(\tau_i)=\theta_i$, so the $\tau_i$ are distinct. Writing $n-\theta_i=(s-\tau_i)^kh_i$ gives $n'=(s-\tau_i)^{k-1}(kh_i+(s-\tau_i)h_i')$, so the coprime factors $(s-\tau_i)^{k-1}$ divide $n'\ne0$; hence $\deg n\ge1+d(k-1)$ and $\deg b_i=\deg n-k\ge(d-1)(k-1)=g$. For $0\le j<g$ and $a\ge0$ the functions $s^jb_i^a$ have weight at most $jU+aV$ and distinct degrees $j+a\deg b_i$, so $H_C(T)\ge\sum_{j<g}(T-jU)/V=gT/V-g(g-1)U/(2V)$; with the powers $s^j$ this gives $H_C(T)\ge T/\min(U,V/g)-O(1)$, whence $\delta_1=\max\{U/2,\min(U,V/g)\}$. The constants depend on $f,k,E,\eps$, the compact set of weights and the constant in the box bounds, but not on the coordinate changes or the coefficients of $C$.

\subsection{\texorpdfstring{Cited Theorem~\ref{cit:surface}}{The direct-surface range}}\label{app:H2-surface}
This is our formulation of~\cite[\S11.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, with the weights constructed at the end of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. For each counted $n$ choose one prime $p_n$. The points $(n,f(n)/p_n^k,p_n)$ have distinct first coordinates, lie on $Z\colon f(x)=yz^k$, and satisfy $|x|\ll X$, $|y|\ll X^d/P^k=X^b\le X^{b'}$ and $|z|\ll X^{\eta'}$, with constants independent of $\eta$. The polynomial $f(x)-yz^k$ is irreducible for every $k\ge1$, being of degree one in $y$ with coprime coefficients $-z^k$ and $f(x)$ in $\C[x,z]$. For the weights $(1,b',\eta')$ it has exact weight $D=\max\{d,b'+k\eta'\}$ with nonzero top part, so weights add under multiplication by it and $H_Z(T)=\mathcal N(T)-\mathcal N(T-D)$, where $\mathcal N(T)$ is the number of monomials of weight at most $T$. Choose an integer $\varrho\ge1$ such that $\varrho b'$ and $\varrho\eta'$ are integers; then the generating function is $(1-t^E)/((1-t)(1-t^\varrho)(1-t^{\varrho b'})(1-t^{\varrho\eta'}))$ with $E=\varrho D=\max(d\varrho,\varrho b'+k\varrho\eta')$, and a root of unity whose order divides $\varrho$, $\varrho b'$ and $\varrho\eta'$ has order dividing $E$, as $k\in\Z$; so $H_Z(T)=\frac D{b'\eta'}\frac{T^2}2+O(T)$, and the surface threshold is $\delta_2=(b'\eta'/D)^{1/2}\le(b'\eta'/d)^{1/2}<0.4999$. Let $\Gamma\subset Z$ be an irreducible curve, defined over $\Q$, meeting the points. If $x$ is constant on $\Gamma$, it carries one point. If $[\C(\Gamma):\C(x)]\ge2$, the monomials $x^j$ and $qx^j$, with $q\in\{y,z\}$ not in $\C(x)$, give $H_\Gamma(T)\ge2T-\max(b',\eta')$, the threshold $1/2$, with no $k$. If $\C(\Gamma)=\C(x)$ and $y$ or $z$ is not a polynomial in $x$, \cite[Lemma~9.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} gives $\ll X^\alpha$ points for every $\alpha>0$. If both are polynomials, $f=y(x)z(x)^k$ with $f$ squarefree and $k\ge2$ forces $z$ to be constant, $z=p_0$; then $p_0^k>X$, as $\Gamma$ meets the points, so $p_0>X^{1/k}$ exceeds every prime dividing $c\operatorname{disc}f$ for large $X$, the $n$ with $p_0^k\mid f(n)$ lie in at most $d$ classes modulo $p_0^k$, and each class contains at most one integer of $(X,2X]$. So $\Gamma$ carries at most $d$ points; this replaces ``a prime $p>X$'' in~\cite[\S11.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. As the only surface in $Z$ is $Z$, Cited Theorem~\ref{cit:affine}, which contains no $k$, applies in $\Z^3$ with $r=2$, $\delta_1=1/2$ and $\delta_2$, and gives the bound $\ll X^{1/2+\delta_2+\eps}\ll X^{1-1/20000}$ for $\eps=1/20000$, the constant depending on $f$, $k$ and $(b',\eta')$. The hypothesis $\eta(1-k\eta/d)\le2495/10000$ is not used in this count; it serves to supply the weights, through Lemma~\ref{lem:surface}. In~\OAI{} the weights rest on the bound ``$b+\eta\le3$'' at the end of~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. As $b+\eta=d-(k-1)\eta$, it holds exactly when $(k-1)\eta\ge d-3$, and it fails at $(d,k,\eta)=(20,12,3/2)$, where $b=2$, $\eta(1-k\eta/d)=3/20$ and $b+\eta=7/2$; this is a point of the direct-surface range of Theorem~\ref{thm:largeprime} for $k=k_0(20)=12$. Lemma~\ref{lem:surface} uses $b+\eta\le d$ instead. The bound that~\OAI{} displays after ``$b+\eta\le3$'', namely $b'\eta'/d\le0.2495+(3e+e^2)/4$ with $e$ as in Lemma~\ref{lem:surface}, still holds for every $k\ge2$ when $\eta\ge1$ and $d\ge4$; only its justification fails. Indeed $b'\eta'\le b\eta+e(b+\eta)+e^2$, and $(b+\eta)/d\le3/4$ in the direct-surface range: otherwise $(k-1)\eta<d/4$, so $k\eta/d\le2(k-1)\eta/d<1/2$ and $\eta(1-k\eta/d)>\eta/2\ge1/2$.

\subsection{\texorpdfstring{Theorem~\ref{thm:H3}}{The quartic band}}\label{app:H2-H3}
For $f=x^4+1$ this is part of~\cite[Prop.~12.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, whose proof runs the argument of~\cite[\S11.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} in one enlarged first quartic cell, in mode~$\mathsf Q$, with~\cite[\S\S4--9]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} at $(d,k)=(4,2)$ and the finite conditions of~\cite[App.~A.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. As $k=2=d-2$, only $p>X$ must be replaced. That proof uses no property of $x^4+1$; the constructions of~\cite[\S12]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} specific to $x^4+1$ (the Euclidean ring $\Z[\zeta_8]$, the unit $1+\sqrt2$, the Pell lemma, the level equation, and a count of quintic values over the full lattice of rank four, which needs $[L:\Q]=4$ for the splitting field $L$) lie outside it and are not used. Let $f$ be a primitive irreducible quartic with positive leading coefficient, and let $S_0$ be as in~\S\ref{app:H2-balanced}.

\begin{lemma}\label{lem:H2-band}
Let $X\ge X_1(f)$ and let $p$ be a prime with $X^{1-\eps_0}<p\le X$. Then $p^2>X$ and $p\notin S_0$. Hence the statement and the proof of~\S\ref{app:H2-balanced} hold verbatim at $(d,k)=(4,2)$ for the pairs $(n,p)$ with $X<n\le2X$, $p^2\mid f(n)$ and such primes $p$, and for the selected points: \textup{(M1)} each $n$ carries at most one selected point; \textup{(M2)} each value of $x$, or of $x'$ after an integral unimodular change, carries at most four selected points in each ideal case.
\end{lemma}

\begin{proof}
We have $p^2>X^{2-2\eps_0}\ge X$ as $\eps_0<1/2$, and $p>X^{1-\eps_0}>\max S_0$ for large $X$; the proof in~\S\ref{app:H2-balanced} uses only these two facts. (M1) holds by the selection. For (M2), $x$ determines $\alpha$, hence the prime $p=|N(\alpha)|/N(\mathfrak c)$; as $p\notin S_0$, the $n$ with $p^2\mid f(n)$ lie in at most four classes modulo $p^2$, each containing at most one integer of $(X,2X]$ because $p^2>X$.
\end{proof}

Lemma~\ref{lem:H2-band} replaces~\cite[Lemma~4.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} on the band, and (M1), (M2) replace its multiplicity conclusion in~\cite[Lemma~6.3, Prop.~9.2 and \S11.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. The restriction $\eta\ge1$ of~\cite[\S11]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} is replaced by a cover of the band by $O(\log X)$ dyadic intervals $[P,2P]\cap(X^{1-\eps_0},X]$, for which $\eta=\log P/\log X\in[1-\eps_0,1]$ and $b=4-2\eta\in[2,2+2\eps_0]$; the direct-surface range is not needed. The other inputs use neither $p>X$ nor a property of $x^4+1$, and hold as they stand for every such quartic: \cite[Thm.~3.1, Lemmas~4.2, 5.1 and~6.1, Props.~5.2, 6.2 and~7.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, \cite[\S7.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and the geometric part of~\cite[Lemma~6.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}; \cite[Prop.~8.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, whose proof depends on $f$ only through the trace form of $K$, the distinctness of the $\theta_i$ and the transitivity of the Galois group on them; \cite[Prop.~8.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, which gives a set $E_f$ of quintic values with $\#(E_f\cap[-2X,2X])\ll_fX^{1/5}$ by a count in a lattice of rank $[L:\Q]$, valid for every $L$; \cite[Lemma~9.1 and Prop.~9.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} with $g=4$; and, from~\cite[\S10]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, the mode-$\mathsf Q$ thresholds and the calculus behind the shift estimate~\cite[(10.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}. With $\Psi_h(U,V;D)=UV/((2U+V)^{h-1}D)^{1/h}$ and $D_0=\min(3U,2V,U+V)$, these thresholds are
\[
 \delta_4=\Psi_4(U,V;U+V),\qquad\delta_3=\Psi_3(U,V;V),\qquad\delta_2=\max\{\Psi_2(U,V;D_0),\,U/\sqrt3\},
\]
and $\delta_1=\max\{U/2,\min(U,V/4)\}$; we put $E_h=\max_{h\le s\le4}\delta_s$.

The enlarged first quartic cell has $\eta_-=1-\eps_0$, $\eta_+=3001/3000$, $b_-=2999/1500$, $b_+=2+2\eps_0$, $t_*=1/2$, $w=24809/100000$, $\tau=1/50000$, hence $m=3w=74427/100000$, $u=(\eta_+-m)/4=76819/1200000$ and $v=(b_+-m)/4=313933/1000000$. At $(d,k)=(4,2)$ the formulas~\eqref{eq:H}, which are~\cite[(10.7)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, give $H(t)=4t+24t^2+16t^3$, $H_a(t)=3t+12t^2+4t^3$ and $H_b(t)=1+12t+12t^2$, so $H(1/2)=10$, $H_a(1/2)=5$ and $H_b(1/2)=10$. The finite conditions are:
\begin{enumerate}[label=(Q\arabic*)]
\item $w^3H(t_*)>\bigl(5(\eta_++b_+t_*)/16\bigr)^4$ and $w^2\min\{H_a(t_*),H_b(t_*)\}>\bigl((\eta_++b_+t_*)/3\bigr)^3$;
\item $0<m<1$ and $m<\min(\eta_-,b_-)$; $u,v>0$ and $3/20\le v/u\le5$;
\item $\delta_4(u,v)<4729/10^5$, $\delta_3(u,v)<5097/10^5$, $\delta_2(u,v)<6899/10^5$ and $\delta_1(u,v)=u$; with $\bar E_h$ the maxima of these bounds over $h\le s\le4$, $1-m-\sum_{h=1}^4\bar E_h-4\tau=1941/100000$;
\item $1-m-2u-2\tau=15319/120000$;
\item $N_{h,a,b}(t)\ge0$ and $N_{h,a,b}(t)^h<(2+t)^{h-1}(a+bt)$ for $t\in\{3/20,5\}$, $2\le h\le4$ and $(a,b)\in\{(1,0),(0,1),(1,1)\}$, with $N_{h,a,b}$ given by the formula of Section~\ref{sec:certificate} with $k=2$.
\end{enumerate}
These are assertions of~\cite[App.~A.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} and, for (Q5), of the endpoint check of~\cite[App.~A]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} at $k=2$. They involve no data of $f$, and were rechecked in exact rational arithmetic by the program \texttt{quartic\_cell\_check.py} in the folder \texttt{h2}, whose output is \texttt{quartic\_cell\_check.log} and whose text is printed in \texttt{ITEM\_H3.md}; the first inequality in (Q1) holds with a relative margin of about $4\cdot10^{-5}$.

\begin{proof}[Proof of Theorem~\ref{thm:H3}]
Fix one dyadic interval and a large $X$. Select one prime and one representation (Lemma~\ref{lem:H2-band}) for each counted $n\notin E_f$, and split the selected points into $O_f(1)$ classes by ideal case and chart; since $\eta\le\eta_+$ and $b\le b_+$, the coordinates satisfy $|x_i|\ll X^{\eta_+/4}$ and $|y_i|\ll X^{b_+/4}$. Take a prime $M\in[X^w,2X^w]$. By~\cite[Lemma~4.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} there are $O(X^m)$ pairs of boxes; by (Q1) and~\cite[Prop.~5.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} the points of each pair lie on $O(1)$ sets $Z$ of bounded degree and affine dimension at most $4$; by (Q2) and~\cite[Prop.~6.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} the pairs fall into groups $j\in\tau\Z\cap[0,m/4]$, group $j$ containing $O(X^{m-4j})$ pairs, in each of which $|x'_i|\ll X^U$ and $|y'_i|\ll X^V$ with $U=u+j+\tau$ and $V=v+j+\tau$. By the geometric part of~\cite[Lemma~6.3]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, there is a set of $\ll X^{2U}$ values of $x'$ outside which $n$ is algebraic over $\C(a_1,\dots,a_4)$ on every irreducible subvariety of $Z$ meeting the points; by (M2) the points with these values of $x'$ number $\ll X^{2U}$, so $\ll X^{m-4j+2(u+j+\tau)}\le X^{1-15319/120000}$ over group $j$, by (Q4). For the remaining points, let $A\subseteq Z$ be irreducible, defined over $\Q$, of bounded degree and dimension $h\ge1$, meeting them. If $n$ or $x'$ is constant on $A$, it contains $O_f(1)$ points by (M1) or (M2). Otherwise $A$ meets the torus, and: for $h=4$, $A$ is a mixed component and~\cite[Prop.~7.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} applies with $D=\lambda U+s_0V\ge U+V$; for $h=3$, \cite[\S7.4]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} gives $D\ge V$, as $n$ is algebraic over $\C(a_1,\dots,a_4)$ on $A$; for $h=2$, \cite[Prop.~8.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} gives $H_A(T)\ge\frac12T^2\min\{(2U+V)D_0/(U^2V^2),3/U^2\}-O(T)$; for $h=1$, \cite[Prop.~9.2]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} with $g=4$ gives the threshold $\delta_1$ or $\ll X^\eps$ points, its small counts resting on (M1), (M2) and~\cite[Lemma~9.1]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, and its equality case $\deg n=5$ placing the inputs in $E_f$. These are the hypotheses of Cited Theorem~\ref{cit:affine} in $\Z^8$, with $r=4$ and the thresholds $\delta_h(U,V)$, uniformly in the finitely many $(U,V)$, so each set $Z$ contributes $\ll X^{\sum_hE_h(U,V)+\eps}$. By (Q2), (Q5) and~\cite[(10.6)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026}, $\delta_h(u+s,v+s)\le\delta_h(u,v)+s$ for $s\ge0$, so $E_h(U,V)\le\bar E_h+j+\tau$ by (Q3), and group $j$ contributes $\ll X^{m-4j+\sum_h(\bar E_h+j+\tau)+\eps}=X^{1-1941/100000+\eps}$. Summing over the $O(1)$ groups, classes and sets and over the $O(\log X)$ intervals, and adding $\#(E_f\cap[-2X,2X])\ll X^{1/5}$, the count in Theorem~\ref{thm:H3} is $\ll X^{1/5}+(\log X)\bigl(X^{1-1941/100000+\eps}+X^{1-15319/120000}\bigr)$; so every $\delta<1941/100000$ is admissible.
\end{proof}

These proofs establish the Cited Theorems with the following details, which~\OAI{} leaves implicit: constants that depend on $f$ and $k$, and in Cited Theorem~\ref{cit:lattice} also on the constants in its hypotheses, and that are uniform in $P$ (hence in $\eta$), the boxes, the charts and $X$; the description of the reverse branches at the common grid base in Cited Theorem~\ref{cit:paired}; the polynomial form $R(A,B)+P(A,B)$, with $\deg P\le d-1$, of the Hilbert function in Cited Theorem~\ref{cit:bicone}, which~\cite[(5.7)]{OAI:Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026} requires; the condition $0<w<1$ in Cited Theorem~\ref{cit:lattice}; positive rational weights, and $n$ nonconstant on $Y$ with $Y$ meeting the torus in every dimension including $h=d$, in Cited Theorem~\ref{cit:hilbert}; constants $\ll_{f,k,E,\eps}$, uniform for weights in a compact set, in Cited Theorem~\ref{cit:curves}; and the exponent $\delta=1/20000$, with a constant depending on $f$, $k$ and the finite set of weights, in Cited Theorem~\ref{cit:surface}.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{plain}

\end{document}